\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}
\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Largest hyperplane sections of a regular simplex at a prescribed distance from its centroid},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{Largest hyperplane sections of a regular simplex at a prescribed distance from its centroid}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
The largest hyperplane section of a regular simplex changes orientation as the cutting plane moves away from the centroid. In every dimension \(n\ge5\), we determine all maximizers on the intermediate interval \(119/100<K\le\sqrt{n-2}\), where \(K=(n+1)t/\sqrt{1+(n+1)t^2}\) for a simplex of side length \(\sqrt2\). The maximum is the largest of explicit two-level volumes, and all tied families attain it. For \(n\ge4\), every maximizer beyond the facet has a shifted normal with full support and at most three coordinate values, with a singleton middle value if there are three. We determine the facet jump and the first transition, after which all maximizers are two-level. In dimension four we specify both subsequent branch crossings. An exponential density representation gives a differential equation between coordinate values. Constrained curvature and weighted-mean inequalities, certified in exact arithmetic, exclude three-level maximizers on the intermediate interval.
\end{abstract}

\vspace{4pt}
{\small
}

\section{Introduction}\label{sec:intro}

The largest hyperplane section of a convex body can change its orientation as the distance from the centroid increases. For a regular simplex, a maximizing section through the centroid contains an \((n-2)\)-face \cite{webb}. At the distance of a supporting facet, the facet itself is maximal. Immediately beyond it, the maximal volume drops and the maximizing orientation changes. The prescribed-distance problem asks for the volume and all the orientations at each distance \cite{nayar-tkocz}. For dimensions two and three, K\"onig \cite[Propositions~1.2--1.3]{konig} determines the full offset profile.

Let \(N=n+1\), \(\Delta_n=\operatorname{conv}(e_1,\ldots,e_N)\subset\mathbb R^N\), and \(\mathbf1=(1,\ldots,1)\). For a unit vector \(a\) with \(\sum_i a_i=0\), let \(A_n(a,t)\) be the Euclidean \((n-1)\)-volume of \(\Delta_n\cap\{x:a\cdot x=t\}\), with zero volume for empty and lower-dimensional sections. Write \(M_n(t)=\max_a A_n(a,t)\), \(L=\sqrt{1+Nt^2}\), \(K=Nt/L\), and \(b=(a-t\mathbf1)/L\). The supporting-facet distance \(t_f=1/\sqrt{nN}\) is \(K=1\). The positive-volume range is \(0\le K<\sqrt n\).

For \(1\le j\le n\), let \(a^{(j)}\) have \(j\) entries \(u_j=\sqrt{(N-j)/(jN)}\) and \(N-j\) entries \(-v_j=-\sqrt{j/((N-j)N)}\). Write \(V_j(t)=A_n(a^{(j)},t)\).

\begin{theorem}[Intermediate offsets]\label{thm:middle}
Let \(n\ge5\) and \(119/100<K\le\sqrt{n-2}\). Then \(M_n(t)=\max_{1\le j\le n}V_j(t)\). The maximizing normals are exactly the coordinate permutations of \(a^{(j)}\) for every winning index \(j\).
\end{theorem}

\begin{theorem}[Structure beyond the facet]\label{thm:structure}
Let \(n\ge4\) and \(1<K<\sqrt n\). Every maximizing shifted normal \(b\) has full support and at most three coordinate values. Its outer values have opposite signs. If it has three values, the middle one occurs once and is negative for \(K\le\sqrt2\) and positive for \(K\ge2\).
\end{theorem}

The profile in Theorem~\ref{thm:profile} starts with the through-facet maximizers, which have \(n-1\) entries equal to \(t\). Beyond the facet, the maximizer is initially unique up to permutation, with two unequal negative shifted coordinates and an equal positive group. The two negatives coincide at a threshold \(K_c(n)>1\), and \(119/100\) marks the start of the intermediate proof range. For \(n\ge5\) the two-level formula then holds from \(K_c(n)\) up to \(\sqrt n\), with every tied maximizing family included. In dimension four the same transition is followed by two crossings between explicitly specified two-level families.

\subsection{Relation to earlier results}\label{sec:literature}

Dirksen \cite[Theorem~2]{dirksen} gave the sharp value through \(t_f\) and an attaining normal. We give an independent density proof of that value and exhaust the equality cases. K\"onig \cite[Theorem~1.1]{konig-outer} established the outer simplex maximum beyond the edge-midpoint distance, corresponding to \(K>\sqrt{n-1}\). His later work \cite[Theorem~1.1 and Proposition~2.3]{konig} supplies the two-level formulas and gives the outer classification for \(n\ge5\) down to \(K>\sqrt{n-2}\). Continuity gives the value at \(K=\sqrt{n-2}\), and Theorem~\ref{thm:middle} determines the equality cases there. K\"onig also stated the outer envelope and crossing in dimension four \cite[Section~4(vii)]{konig}. Section~\ref{sec:outer-2} proves the strict comparison for the remaining unequal-pair family on the full feasible domain, including at the crossing.

Brazitikos and Pandis \cite[Theorems~4.1--4.2]{brazitikos-pandis} established the small-offset profile for \(K<1/\sqrt2\) and developed the fixed-support variational framework used below. Ambrus and G\'argy\'an \cite[Theorem~2]{ambrus-gargyan} bounded the number of distinct nonzero values at critical central slices of the simplex. Here the nonzero prescribed sum gives an equation on each interval between coordinate values. Its integral restricts the number and signs of the values, and the second variation rules out zeros and repetitions of the middle value. Tang \cite{tang} used the exponential representation and Fourier analysis to obtain an asymptotically sharp minimum for central simplex sections. For central cube sections, Ambrus and G\'argy\'an \cite{ambrus-gargyan-cube} proved the existence of nondiagonal critical sections in every dimension at least four. Our problem requires a global comparison among the critical families as the offset varies.

Related rigidity questions in convex geometry also combine an analysis of critical configurations with sharp comparison. Kipp \cite{kipp} used first-order variations to show that a polytopal local maximizer of the isotropic constant with a simplicial vertex is a simplex. Iriyeh and Shibata \cite{iriyeh-shibata} determined the sharp volume-product bounds and equality families for two symmetry classes in dimension three. Liu, Xiong and Yang \cite{liu-xiong-yang} derived quantitative stability for several convex-body inequalities from a quadratic estimate for the cone-volume measure. In simplex slicing, the prescribed distance enters both the variational constraints and the comparison selecting the equality families.

Section~\ref{sec:foundation} relates the section volume to the density of a sum of independent exponentials. Section~\ref{sec:levels} proves Theorem~\ref{thm:structure}. The near-facet transition and the right-hand limit are proved in Sections~\ref{sec:transition} and \ref{sec:facet}. The intermediate proof then reduces to curvature inequalities in dimensions five through sixteen and weighted-mean inequalities in higher dimensions. The sign checks use exact rational and outward-rounded interval arithmetic.

\section{The offset profile}\label{sec:profile}

The two-level branch volumes from K\"onig \cite[Proposition~2.3]{konig} are
\begin{equation}\label{eq:branches}
 V_j(t)=\frac{\sqrt N}{(n-1)!}\binom{N-2}{j-1}
 \frac{(u_j-t)^{N-j-1}(v_j+t)^{j-1}}{(u_j+v_j)^{N-1}}
 \qquad (t_f<t<u_j).
\end{equation}
For \(t>t_f\) and \(t\ge u_j\), set \(V_j(t)=0\).

To state the branch just beyond the facet, let \(m=n-1\). For \(1<K<\sqrt2\), let \(Z_K\) be the positive solution of \((K+z)^2+2z^2/m=2\). For \(0\le z\le Z_K\), define
\begin{equation}\label{eq:profile-scalar}
\begin{gathered}
 p,q=\frac{K+z\ \pm\sqrt{2-(K+z)^2-2z^2/m}}2,
 \qquad G_z(x)=\left(\frac{x}{x+z/m}\right)^m,\\
 R_K(z)=
 \begin{cases}
 [G_z(p)-G_z(q)]/(p-q), & p>q,\\
 G_z'(p), & p=q.
 \end{cases}
\end{gathered}
\end{equation}
Here \(G_z'\) differentiates in \(x\). Set \(r_3=4-\sqrt{15}\). For \(m\ge4\), let \(r_m\) be the unique root in \((0,1/(2m))\) of
\[
 m(m-1)(m-2)r^3-9m(m-1)r^2+18mr-6=0.
\]
Define \(K_c(n)=(2-mr_m)/\sqrt{2+mr_m^2}\). For \(1<K<K_c(n)\), let \(z_*\in(0,Z_K)\) be the unique solution of \(R_K'(z_*)=0\), where the derivative holds \(K\) fixed.

\begin{theorem}[Values and all equality cases]\label{thm:profile}
Let \(n\ge4\). The normals below are taken up to coordinate permutation.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item For \(0\le t\le t_f\), put \(D_t=\sqrt{2-(n^2-1)t^2}\). The volume is \(M_n(t)=\sqrt N/((n-1)!D_t)\), and the unique family is
\[
 \left(\frac{D_t-(n-1)t}{2},\
  \underbrace{t,\ldots,t}_{n-1},\
  -\frac{D_t+(n-1)t}{2}\right).
\]
At \(t_f\) this gives the supporting facets. The right-hand limit is
\[
 \lim_{t\downarrow t_f}M_n(t)=\frac{\sqrt n}{(n-1)!}
 \left[1-\left(\frac{n-1}{n}\right)^{n-1}\right].
\]
It is also the supremum of the nonfacet section volumes at \(t_f\), with every such volume strictly smaller.
\item For \(1<K<K_c(n)\), the unique maximizing shifted normal is \((-p,-q,z_*/m,\ldots,z_*/m)\), with \(p>q>0\) from \eqref{eq:profile-scalar} at \(z_*\). Its volume is \(\sqrt{N-K^2}\,R_K(z_*)/(n-1)!\). At \(K=K_c(n)\) the branch reaches \(z_*=Z_K\) and the two negatives coincide, giving \(a^{(n-1)}\).
\item For \(n\ge5\) and \(K_c(n)\le K<\sqrt n\),
\[
 M_n(t)=\max_{1\le j\le n}V_j(t).
\]
The maximizing normals are precisely all the \(a^{(j)}\) whose values achieve this maximum. At every \(K_c(n)\le K\le119/100\) the sole winning index is \(n-1\), and at every \(\sqrt{n-2}<K<\sqrt n\) it is \(1\). If \(t_1<t_2\) in the two-level range, every winning index at \(t_2\) is at most every winning index at \(t_1\). Ties occur at isolated offsets. The finite comparison specifies the winning multiplicities and their switch offsets implicitly in general.
\item For \(n=4\), write \(t_c=K_c(4)/\sqrt{5(5-K_c(4)^2)}\), \(t_s=1/\sqrt{10}\), and let \(t_{\mathrm{out}}\) be the unique crossing of \(V_1,V_2\) in \((\sqrt{2/15},\sqrt{3/10})\). The sole winning indices on \([t_c,t_s)\), \((t_s,t_{\mathrm{out}})\), and \((t_{\mathrm{out}},2/\sqrt5)\) are \(3,2,1\), respectively, and the maximum is the corresponding \(V_j(t)\). At each of \(t_s,t_{\mathrm{out}}\), both adjacent families attain the common volume and exhaust equality.
\end{enumerate}
\end{theorem}

Here \(K_c(n)\) is the geometric transition. For \(n\ge5\), \(1<K_c(n)<7/6<119/100\). The intermediate proof starts at \(119/100\), where the near-facet analysis still applies. The outer result of K\"onig \cite[Theorem~1.1]{konig} starts at \(\sqrt{n-2}<K\), on the same offset scale. Its lower endpoint is included in Theorem~\ref{thm:middle}.

For \(t\ge\sqrt{n/N}\), all section volumes are zero. Indeed \(a_i^2\le n\sum_{j\ne i}a_j^2=n(1-a_i^2)\) by the zero sum and Cauchy--Schwarz. Equality for a positive \(a_i\) forces the other coordinates to equal \(-a_i/n\), so a section at \(t=\sqrt{n/N}\) is at most a vertex.

\begin{proof}[Monotonicity in Theorem~\ref{thm:profile}(iii)]
The two-level competitors cross at most once in the positive-volume range above the facet. For the branch volumes in \eqref{eq:branches}, put \(s_j=u_j-v_j\). Since \(u_jv_j=1/N\) and \(ju_j=(N-j)v_j\), the logarithmic derivative in \(t\) is
\[
g(s_j)=\frac{-s_j-(N-2)t}{1/N+s_jt-t^2},
 \qquad
 g'(s)=\frac{(N-1)t^2-1/N}{(1/N+st-t^2)^2},
\]
where \(g'\) differentiates with respect to \(s\) at fixed \(t\). For \(i<j\) and \(t_f<t<u_j<u_i\), the denominator is positive throughout \([s_j,s_i]\), \(g'(s)>0\) and \(s_j<s_i\). Thus \(A_n(a^{(j)},t)/A_n(a^{(i)},t)\) strictly decreases in \(t\). A branch of index \(j\) has zero volume for \(t>t_f\) with \(t\ge u_j\), since at \(t=u_j\) it cuts out the face of dimension \(j-1\le n-2\). The case \(j=n\) cannot have \(t=u_j>t_f\). The finite maximum is positive, since \(a^{(1)}\) contributes positive volume. Suppose \(i\) wins at \(t_1\) and \(j>i\) wins at \(t_2>t_1\). Positivity at \(t_2\) requires \(t_2<u_j<u_i\), so both branches are positive at both offsets. Their ratio \(V_j/V_i\) decreases strictly and is at most one at \(t_1\). It is therefore strictly below one at \(t_2\), a contradiction. The same strict decrease gives at most one tie for each pair of positive branches. Finiteness of the list makes every tie for the maximum isolated.
\end{proof}

\section{Density and foundational comparisons}\label{sec:foundation}
The density representation below will also be used at signed sums \(\kappa=\sum_i b_i\) after reflecting the normal.
\subsection{Density and section volume}\label{sec:foundation-1}

Let \(E_i\) be independent exponential random variables of rate \(1\), with density \(e^{-x}\mathbf1_{x>0}\). For a real vector \(b\) with at least two nonzero coordinates let \(F(b)\) be the continuous density of \(\sum_i b_i E_i\) at zero. A nonzero summand has a bounded integrable density and the convolution of two such densities is continuous, by continuity of translation in \(L^1\) applied to one factor and the \(L^\infty\) bound on the other. Further convolution preserves continuity. In particular, for each fixed \(b\) the density value is unambiguous. Positive dilations satisfy \(F(\alpha b)=F(b)/\alpha\), and \(F(-b)=F(b)\).

For any unit \(b\) with \(\kappa=\sum_i b_i\) and \(|\kappa|<\sqrt N\), define \(F_\Delta(b)\) also for a vector with only one nonzero coordinate by
\[
F_\Delta(b)=
 \frac{(n-1)!}{\sqrt{N-\kappa^2}}\operatorname{vol}_{n-1}(\Delta_n\cap b^\perp).
\]
For a vector with at least two nonzero coordinates, \(F_\Delta(b)=F(b)\). To see this, choose \(j\) with \(b_j\ne0\). Solve \(b\cdot z=0\) for \(z_j\) and integrate the joint exponential density over \(z_i\ge0\), \(i\ne j\), requiring that the solved \(z_j\) be nonnegative. The conditional density contributes \(1/|b_j|\), which equals the Euclidean area element of the solved plane relative to the free variables because \(\|b\|_2=1\). Values where the solved coordinate is zero have measure zero since another \(b_i\ne0\). Equivalently this computes the integral of \(e^{-\sum_i z_i}\) over \(z\in b^\perp\cap\mathbb R^N_{\ge0}\) with Euclidean \((N-1)\)-measure. On \(b^\perp\), the linear functional \(z\mapsto\mathbf1\cdot z\) has gradient of length \(\sqrt{N-\kappa^2}\). Its section at height \(r>0\) is \(r(\Delta_n\cap b^\perp)\). Integrating in an orthonormal coordinate along that gradient gives the displayed formula using \(\int_0^\infty r^{n-1}e^{-r}\,dr=(n-1)!\). For \(b=\pm e_j\), the section is the facet \(x_j=0\), so \(F_\Delta(b)=1\). This facet has volume \(\sqrt n/(n-1)!\), since the Gram matrix of the \(n-1\) edge vectors from one of its vertices is \(I+\mathbf1\mathbf1^{\mathsf T}\), of determinant \(n\).

For a prescribed offset \(t\), write
\begin{equation}\label{eq:foundation-2}
L=\sqrt{1+Nt^2},\qquad K=\frac{Nt}{L},\qquad
 b=\frac{a-t\mathbf1}{L}.
\end{equation}
This identifies the admissible normals bijectively with \(\mathcal B_K=\{b:\|b\|_2=1,\ \sum_i b_i=-K\}\). Indeed the inverse is \(a=t\mathbf1+Lb\), and the norm and sum follow by substitution. The section agrees with \(\Delta_n\cap b^\perp\). Moreover \(t<t_f\) is equivalent to \(K<1\), the boundary \(t=t_f\) to \(K=1\), and \(\sqrt{N-K^2}=\sqrt N/L\). For \(|\kappa|<1\), every unit vector of sum \(\kappa\) has both signs. If all entries had one weak sign, \((\sum_i b_i)^2\ge\sum_i b_i^2=1\).

We use the formula
\begin{equation}\label{eq:foundation-3}
F(b)=\frac1{2\pi}\int_{\mathbb R}\prod_{b_j\ne0}(1+i u b_j)^{-1}\,du
 \qquad(\text{at least two nonzero coordinates}).
\end{equation}
For completeness, at variance \(\epsilon>0\) convolve the density with a centered Gaussian of variance \(\epsilon\). The Gaussian integral writes its kernel as \((2\pi)^{-1}\int_{\mathbb R}e^{-iuy}e^{-\epsilon u^2/2}\,du\). Fubini and the elementary exponential transform give \eqref{eq:foundation-3} with the extra factor \(e^{-\epsilon u^2/2}\), using either sign of \(u\) by reflection. On the density side the Gaussian convolution tends to the original value at zero by boundedness and continuity. On the transform side the product in \eqref{eq:foundation-3} is absolutely integrable, so dominated convergence gives \eqref{eq:foundation-3}. At any vector with two nonzero coordinates, in a neighborhood the transforms of those two coordinates alone give a uniform integrable majorant. Thus \(F\) is continuous there even when some other coordinates vanish or change sign. This in particular gives existence of a maximum on \(\mathcal B_K\) for \(K\ne1\) in the offset range of the problem, since a one-coordinate unit vector has coordinate sum \(1\) or \(-1\). At \(K=1\) existence will follow from the explicit facet value and bound below.

\subsection{Two density bounds}\label{sec:foundation-2}

\textbf{One strict sign on one side.} Let \(\|b\|_2=1,\ |\kappa|=|\sum_i b_i|<1\) and suppose \(b\) has exactly one positive entry \(p_*>0\). Denote the opposite magnitudes including zeros by \(d_j\ge0\). By integrating the single positive exponential against the other variables,
\[
F(b)^{-1}=p_*\prod_j(1+d_j/p_*).
\]
Set \(S=\sum_j d_j=p_*-\kappa\) and \(e_2=\sum_{i<j}d_i d_j=[(p_*-\kappa)^2-1+p_*^2]/2\). Write \(D=\sqrt{2-\kappa^2}\). The equation \(e_2\ge0\) and \(p_*>0\) give \(p_*\ge(\kappa+D)/2\), since the other root is negative. Keeping the terms of degree at most two in the product gives
\[
F(b)^{-1}\ \ge\ p_*+S+e_2/p_*
 =3p_*-2\kappa+\frac{\kappa^2-1}{2p_*}.
\]
The last expression is strictly increasing on \(p_*>0\) and has value \(D\) at \(p_*=(\kappa+D)/2\). Equality \(F(b)=1/D\) forces that value of \(p_*\), hence \(e_2=0\), and therefore exactly one opposite entry is nonzero. Conversely those two nonzero entries attain equality. Reflection gives the assertion when there is exactly one negative entry.

\textbf{Bound from the largest coordinate.} Let \(\|b\|_2=1\), with at least two nonzero coefficients, \(m=\max_i|b_i|\), and \(R=\sqrt{1-m^2}\). Then
\begin{equation}\label{eq:foundation-4}
F(b)\le\frac{1}{m+R},\qquad
 m\le 1/\sqrt2\ \Longrightarrow\ F(b)\le 1/\sqrt2.
\end{equation}
To prove this, the symmetric decreasing rearrangement of the density of \(b_iE_i\) is \(|b_i|^{-1}e^{-2|x|/|b_i|}\) for \(b_i\ne0\). This follows by comparing the lengths of every superlevel interval. Apply the Brascamp--Lieb--Luttinger rearrangement inequality \cite[Theorem~1.2]{bll} to the convolution integral at zero, with arguments \(x_1,\ldots,x_{k-1},-\sum_{i=1}^{k-1}x_i\) for \(k\) nonzero entries. This bounds \(F(b)\) by the value at zero of the convolution of the rearranged densities. Their Fourier transforms, by integrating separately on the two half-lines, are \((1+b_i^2u^2/4)^{-1}\). Keeping the factor of magnitude \(m\) and using \(\prod_i(1+y_i)\ge1+\sum_i y_i\) on the other factors bounds the integral by the convolution value for the two rearranged densities of magnitudes \(m,R\). Their convolution at zero is \(1/(m+R)\) by direct integration. If all \(b_i^2\le1/2\), concavity gives \(\log(1+b_i^2u^2/4)\ge 2b_i^2\log(1+u^2/8)\). After summing, the comparison integrand is that of two rearranged densities of magnitude \(1/\sqrt2\). This gives the second bound in \eqref{eq:foundation-4}.

When \(\kappa=-K\), \(0<K<1\), the admissible two-entry vector
\begin{equation}\label{eq:foundation-5}
(p,-q,0,\ldots,0),\qquad
 D=\sqrt{2-K^2},\quad p=(D-K)/2,\quad q=(D+K)/2
\end{equation}
has \(F=1/D\). For any vector achieving at least \(1/D\), \eqref{eq:foundation-4} gives \(m>1/\sqrt2\) and \(m+R\le D\). Since \(m^2+R^2=1\), this implies \(m-R\ge K\). The function \(m\mapsto m-\sqrt{1-m^2}\) is increasing on \((1/\sqrt2,1)\) and has value \(K\) at \(m=q\). Hence at any such vector
\begin{equation}\label{eq:foundation-6}
m\ge q,\qquad R\le p.
\end{equation}
The largest magnitude is unique.

\subsection{Variations on the nonzero support}\label{sec:foundation-3}

The following calculation uses the fixed-support variational setup of Brazitikos and Pandis \cite[Theorem~4.2]{brazitikos-pandis}. We give the identities and the additional estimates needed in the wider range.

Work at a local maximum on the set of unit vectors of sum \(\kappa\) with the zero coordinates held fixed. Indices in this section run only over the nonzero coordinates. Assume both signs occur. Differentiation in \eqref{eq:foundation-3} is valid twice on that support because \(|u|/|1+iub_i|\) is uniformly bounded in a neighborhood, and the original integrand is uniformly integrable there. Write \(P(u)=\prod_j(1+iub_j)^{-1}\), \(U_i(u)=(1+iub_i)^{-1}\), and set
\[
J_i=\frac1{2\pi}\int u^2 P(u)U_i(u)^2\,du,\qquad
 K_{ij}=\frac1{2\pi}\int u^2 P(u)U_i(u)U_j(u)\,du\quad(i\ne j).
\]
The gradient difference and Hessian entries are
\[
F_i-F_j=-(b_i-b_j)K_{ij},\qquad
 F_{ii}=-2J_i,\qquad F_{ij}=-K_{ij}.
\]
Here the first identity uses \(U_i-U_j=-iu(b_i-b_j)U_iU_j\). The tangent space is given by \(\sum_i h_i=\sum_i b_i h_i=0\). Indeed the constraints give a sphere centered at \((\kappa/s)\mathbf1\) within the affine sum hyperplane on a support of \(s\) indices, with positive radius because both signs occur. Each nonzero tangent vector \(h\) is the initial velocity of the great circle on this sphere with that velocity. The acceleration at zero is \(-\|h\|_2^2(b-(\kappa/s)\mathbf1)/(1-\kappa^2/s)\). Consequently there are scalars \(c,\mu\) such that \(F_i=-c b_i+\mu\), and the second derivative along each circle gives
\begin{equation}\label{eq:foundation-7}
Q(h):=h^{\mathsf T}\nabla^2 F(b)h+c\|h\|_2^2\le0.
\end{equation}
Euler's relation \(\sum_i b_iF_i=-F\) from homogeneity gives \(c=F+\kappa\mu\). Put \(\delta=2\mu-\kappa c\). Then
\begin{equation}\label{eq:foundation-8}
(2-\kappa^2)c=2F+\kappa\delta.
\end{equation}

The gradient difference gives \(K_{ij}=c\) whenever \(b_i\ne b_j\). For a level \(r\ne0\) with multiplicity \(m_r\), write \(J_r\) for the common \(J_i\) in that level. When \(b_i=b_j=r\), \(K_{ij}=J_r\). For \(m_r\ge2\), the tangent vector \(e_i-e_j\) and \eqref{eq:foundation-7} give \(J_r\ge c\). Differentiating Euler's relation gives \(\sum_j b_jF_{ij}=-2F_i\). For \(b_i=r\), this yields
\begin{equation}\label{eq:foundation-9}
(m_r+1)J_r=(m_r-2)c+\delta/r,\qquad
 m_r\ge2\ \Longrightarrow\ \delta/r\ge3c.
\end{equation}
The first equality also holds when \(m_r=1\). To verify it, the equivalent row identity is \(2rJ_r=2(-cr+\mu)-[(m_r-1)rJ_r+c(\kappa-m_r r)]\).

For any tangent vector \(h\) which is constant within each level, with value \(h_r\) at that level, equation \eqref{eq:foundation-7}'s quadratic form can be written exactly as
\begin{equation}\label{eq:foundation-10}
Q(h)=\sum_r m_r(3c-\delta/r)h_r^2
     =3c\|h\|_2^2-\delta\sum_i h_i^2/b_i.
\end{equation}
For the computation, cross terms from distinct levels sum to \(c\sum_r m_r^2h_r^2\) since \(\sum_r m_rh_r=0\). The Hessian terms within level \(r\) sum to \(-m_r(m_r+1)J_rh_r^2\). Add \(cm_rh_r^2\) and substitute \eqref{eq:foundation-9}.

At a maximum we may reflect the vector, that is, replace \(b\) by \(-b\), to assume \(\delta\ge0\). This changes \((\kappa,\mu,\delta)\) to \((-\kappa,-\mu,-\delta)\) and preserves \(F,c\), by reflection invariance and uniqueness of the multipliers. If \(\delta=0\) choose orientation with \(\kappa\ge0\). Reflection is used only for this analysis, so the geometric admissibility condition in \eqref{eq:foundation-2} retains its original sign.

\textbf{Case \(\kappa\ge0\).} By \eqref{eq:foundation-8}, \(c>0\) since \(F>0,\ \delta\ge0,\ |\kappa|<1\). A negative level cannot repeat by \eqref{eq:foundation-9}. If there are three negative entries at distinct indices, the differences of the three levels, taken cyclically as components on those indices, give a nonzero tangent vector. It is constant on every repeated level, and \eqref{eq:foundation-10} gives \(Q(h)\ge3c\|h\|^2>0\). If there are exactly two negatives \(-u,-v\), \(u>v>0\), put \(S=\sum_{b_i>0}b_i\) and \(T=\sum_{b_i>0}b_i^2\), and use the tangent vector
\begin{equation}\label{eq:foundation-11}
h_i=b_i/S\quad(b_i>0),\qquad
 x=h_{-u}=\frac{T/S+v}{u-v},\qquad h_{-v}=-1-x.
\end{equation}
Its positive entries sum to \(1\) and their scalar product with \(b\) is \(T/S\). The negative entries sum to \(-1\) and contribute \(-T/S\) to that scalar product. It satisfies the block condition for \eqref{eq:foundation-10}. The weighted Cauchy inequality yields \(x^2/u+(1+x)^2/v\ge1/(u+v)\). Since \(S=u+v+\kappa\ge u+v\),
\[
-\sum_i h_i^2/b_i=x^2/u+(1+x)^2/v-1/S\ge0.
\]
Again \eqref{eq:foundation-10} gives \(Q(h)>0\). This leaves exactly one negative.

\textbf{Case \(\kappa=-K<0,\ \delta>0\).} Now assume the local maximum achieves at least the value in \eqref{eq:foundation-5}, as any global maximum does. With the notation of \eqref{eq:foundation-5} and \eqref{eq:foundation-6}, \eqref{eq:foundation-8} gives \(c>-K\delta/D^2\), and
\begin{equation}\label{eq:foundation-12}
\frac{1}{2p}=\frac{1}{D-K}>\frac{3K}{D^2},
 \qquad
 D^2-3KD+3K^2=(D-3K/2)^2+3K^2/4>0.
\end{equation}
Every repeated negative level has magnitude at most \(p\) by \eqref{eq:foundation-6}. Then \(\delta/r\le-\delta/p<3c\) for such a level \(r\), contradicting \eqref{eq:foundation-9}.

Suppose there are at least three negatives. If the dominant coordinate is positive, take a cyclic-difference tangent vector on three negative singleton levels as in the preceding case. Each magnitude on that support is at most \(p\), so \(-\sum_i h_i^2/b_i\ge\|h\|^2/p\). If the dominant coordinate is negative, take it and any two more negative entries. For entries \(-m,-u,-v\) with \(m>u,v\), choose components \((u-v,v-m,m-u)\). Their sum and their scalar product with these entries are zero. Since \((m-v)^2+(m-u)^2\ge(u-v)^2\), at least half the squared norm lies on the two small magnitudes. Thus in this case also \(-\sum_i h_i^2/b_i\ge\|h\|^2/(2p)\). In both cases \eqref{eq:foundation-10} and \eqref{eq:foundation-12} give \(Q(h)>0\).

It remains to rule out exactly two negatives \(-u,-v\), \(u>v>0\). Use \eqref{eq:foundation-11}, where \(S=u+v-K>0\) and \(x\ge0\). If the dominant coordinate is negative it is \(-u\). By \eqref{eq:foundation-6},
\[
v\le p,\qquad S\ge p+v,\qquad T\le p^2-v^2,\qquad
 \frac{T}{S^2}\le\frac{p-v}{p+v}.
\]
Here \(u-K\ge q-K=p\). Comparing the reciprocal sum to \(\|h\|^2/(2v)\) and discarding \(x^2/u\ge0\) gives
\[
\begin{aligned}
 -\sum_i h_i^2/b_i-\frac{\|h\|^2}{2v}
 &\ge \frac{(1+x)^2-x^2-(p-v)/(p+v)}{2v}
              -\frac1{p+v}\\
 &=\frac{x}{v}\ge0.
 \end{aligned}
\]
If the dominant coordinate is positive, then \(p\le S\le u+v\le\sqrt2p\), \(T\ge m^2\ge p^2\), and \(u-v\le p\). Hence \(x\ge1/\sqrt2\). Put \(H=x^2+(1+x)^2\ge2+\sqrt2>3\). The bounds \(u,v\le p\), \(S\ge p\), and \(T\le S^2\) give
\[
-\sum_i h_i^2/b_i\ \ge\ (H-1)/p\ \ge\ (H+1)/(2p)
                      \ \ge\ \|h\|^2/(2p).
\]
Either sign of the dominant coordinate therefore leads to \(Q(h)>0\) by \eqref{eq:foundation-10} and \eqref{eq:foundation-12}. This leaves exactly one negative in the chosen orientation.

\subsection{Completion through the facet}\label{sec:foundation-4}

For \(0<t<t_f\), apply Section~\ref{sec:foundation-3} to a global maximizer using \eqref{eq:foundation-5} for its lower bound. For \(t=0\), the case \(\kappa\ge0\) applies after reflection without \eqref{eq:foundation-5} or \eqref{eq:foundation-6}. In both cases the conclusion gives a single strict sign on one side, so Section~\ref{sec:foundation-2} implies the sharp value \(F=1/\sqrt{2-K^2}\). Its equality condition, in the original orientation \(\kappa=-K\), is exactly a permutation of \eqref{eq:foundation-5}, also valid at \(K=0\). Undoing \eqref{eq:foundation-2} gives the normal in Theorem~\ref{thm:profile}(i), since \(LD=D_t\) and \(LK=Nt\).

At \(K=1\), \(-e_j\) gives \(F_\Delta=1\). Every other point of \(\mathcal B_1\) has at least two nonzero coordinates. With \(m,R>0\) and \(m^2+R^2=1\), the first inequality of \eqref{eq:foundation-4} gives \(F_\Delta<1\). Thus only the facets maximize at this offset. Substitution in the volume formula gives the endpoint of Theorem~\ref{thm:profile}(i). For positive \(t\ne t_f\) a supporting section has dimension at most \(n-2\), since an \((n-1)\)-dimensional face of a simplex is a facet and all facets have distance \(t_f\). The vertex-parallel section oriented toward a vertex has positive volume for \(0<t<\sqrt{n/(n+1)}\), by positive homothety of the opposite facet. Hence a supporting section can maximize only at \(t_f\).

\subsection{Right-hand limit at the facet}\label{sec:foundation-5}

For \(K\ge1\) consider \(b=(-q,u)\in\mathcal B_K\) with \(b\to-e_1\), \(u\in\mathbb R^n\) and \(u\ne0\). The letter \(q\) here denotes the magnitude of the coordinate tending to \(-1\). Put \(Y=\sum_{j=1}^n u_jE_j\) using independent rate-one exponentials. Conditioning on \(Y\) in the single negative summand of coefficient \(-q\) gives
\begin{equation}\label{eq:foundation-13}
F(b)=q^{-1}\mathbb E[e^{-Y/q}\mathbf1_{Y\ge0}].
\end{equation}
Along a subsequence with \(u/\|u\|\to v\), the vector \(v\) has norm \(1\) and \(\sum_j v_j\le0\), because \(\sum_j u_j=q-K\le0\). There is no atom at zero in \(\sum v_j E_j\) by conditioning on any nonzero coefficient. The integrand excluding \(q^{-1}\) in \eqref{eq:foundation-13} is bounded by \(1\). Dominated convergence gives the limit \(\mathbb P(\sum_j v_j E_j\ge0)\).

The centered vector \(w=v-(\sum_j v_j/n)\mathbf1\) has a scalar product with \((E_j)\) at least that of \(v\). If \(w=0\), the original probability is zero since \(v\) is a negative constant unit vector. Otherwise the probability is bounded above by the \(w\)-positive central halfspace volume fraction of \(\Delta_{n-1}\), because \((E_j)/\sum_j E_j\) is uniform there. For this last statement, use coordinates \(E_j=r x_j\) with \(r=\sum E_j>0\), \(x_n=1-\sum_{j<n}x_j\). The Jacobian is \(r^{n-1}\) and the density is \(e^{-r}\), so the distribution of \(x\) is constant on that simplex. By Gr\"unbaum's centroid inequality \cite[Theorem~2 and Section~3]{grunbaum}, the complementary central halfspace contains a fraction at least \(((n-1)/n)^{n-1}\), so the limit is at most \(C_n:=1-((n-1)/n)^{n-1}\).

The bound is achieved by limit direction \(v=(1,\ldots,1,-(n-1))/\sqrt{n(n-1)}\). Its positive halfspace corresponds to \(x_n\le1/n\), whose complement is a homothetic simplex of volume fraction \(((n-1)/n)^{n-1}\). For \(K>1\) close to \(1\), set
\begin{equation}\label{eq:foundation-14}
r=\sqrt{K-1},\qquad q=\sqrt{1-r^2},\qquad
 \lambda=(q-K)/(nr),\qquad
 u=r(\sqrt{1-n\lambda^2}\,v+\lambda\mathbf1).
\end{equation}
Then \(\lambda\to0,\ \|u\|=r,\ \sum_j u_j=q-K\), so these feasible vectors approach \(-e_1\) with the desired limiting direction.

Define
\[
U_n=\sup\{F(b): b\in\mathcal B_1,\ b\notin\{-e_1,\ldots,-e_N\}\}.
\]
In fact \(U_n<1\). Otherwise take a sequence in that set with \(F\to1\) and a convergent subsequence. At a limit different from the excluded points, continuity of \eqref{eq:foundation-3} and \eqref{eq:foundation-4} contradict \(F\to1\). At an excluded point, \eqref{eq:foundation-13} and the upper bound \(C_n<1\) contradict that limit.

The right-hand limit is
\begin{equation}\label{eq:foundation-15}
\lim_{t\downarrow t_f} M_n(t)
   =\frac{\sqrt n}{(n-1)!}\max\{C_n,U_n\}.
\end{equation}
For the upper bound, take maximizing vectors along any sequence \(K>1\) approaching \(1\). Every convergent subsequence with limit away from \(-e_j\) has limiting \(F\le U_n\) by \eqref{eq:foundation-3}. At a facet vector, pass to a further subsequence as in \eqref{eq:foundation-13} for the bound \(C_n\). This bounds the limsup. For the liminf, \eqref{eq:foundation-14} provides \(C_n\). For each \(b\) in the supremum defining \(U_n\), use the feasible vector
\[
-\frac K N\mathbf1+
 \sqrt{\frac{1-K^2/N}{1-1/N}}\left(b+\frac1N\mathbf1\right).
\]
Its limit is \(b\) and its \(F\)-value tends to \(F(b)\). Taking the supremum provides \(U_n\) for the liminf. Finally \(\sqrt{N-K^2}\to\sqrt n\), giving \eqref{eq:foundation-15} and the strict jump.

\subsection{A divided difference in dimension four}\label{sec:foundation-6}

Consider a local maximizer whose five shifted coordinates have two of one sign and three of the other. Reflect to take coefficients \(p,q,-d_1,-d_2,-d_3\) with \(p\ge q>0\) and \(d_i>0\). If \(p=q\) there is a repeated level. Suppose \(p>q\) and the \(d_i\) are pairwise distinct. Set \(s=p+q,\ w=pq,\ y=d_1d_2d_3,\ h=s-\kappa,\ e=(h^2+s^2-1)/2-w\), where \(\kappa=p+q-\sum_i d_i\). The \(d_i\) have sum \(h\) and pairwise-product sum \(e\) by the unit norm constraint. The variables \((s,w,y)\) can vary in a neighborhood of this point. The positive pair is recovered from \(X^2-sX+w\) and the negative magnitudes from \(X^3-hX^2+eX-y\). Each original root is positive and simple, so one can choose disjoint positive intervals about the roots of each polynomial with opposite signs at their endpoints, and the signs persist under small variations. The recovered coordinates satisfy the constraints.

Writing \(P_3(X)=\prod_i(X+d_i)\), convolution of the two positive exponential terms gives the density \((e^{-z/p}-e^{-z/q})/(p-q)\) at \(z>0\), by elementary integration. Averaging this over the negative sum yields
\[
F=\frac{p^3/P_3(p)-q^3/P_3(q)}{p-q}.
\]
At a local maximum \(\partial_y F=0\), so \(P_3(p)/p^{3/2}=P_3(q)/q^{3/2}\). Also \(P_3(X)=AX+B\) at \(X=p,q\), where \(A=s^2+hs+e-w>0\) and \(B=y-w(s+h)\). This follows by reducing the cubic modulo \(X^2-sX+w\). Positivity follows because \(A=(P_3(p)-P_3(q))/(p-q)>0\). The critical equation is linear in \(B\), with nonzero coefficient \(q^{3/2}-p^{3/2}\). Thus for \(w\) near its original value at fixed \(s\), there is a continuous choice of \(y\) preserving the equation and staying in the feasible neighborhood. Along this curve, set \(z=\sqrt w\) and compute
\[
F=\frac{1}{A}\left(\frac{p^{3/2}-q^{3/2}}{p-q}\right)^2
   =\frac{(s+z)^2}{(s+2z)A},\qquad
 \frac{\partial}{\partial z}\log F
   =\frac{2z}{(s+z)(s+2z)}+\frac{4z}{A}>0.
\]
Here \(A=s^2+hs+(h^2+s^2-1)/2-2z^2\). Increasing \(w\) contradicts local maximality. Therefore every local maximum in that strict sign split has a repeated normal coordinate.

\subsection{Sign-class comparisons beyond the facet}\label{sec:foundation-7}

\subsubsection{Exactly two negative shifted coordinates}\label{sec:foundation-7-1}

Let \(K\ge1\), and let \(b\in\mathcal B_K\) have two negative entries \(-p,-q\) with \(p\ge q>0\) and remaining entries \(d_j\ge0\), \(1\le j\le n-1\). Suppose the section has positive volume, so \(S=\sum_j d_j=p+q-K>0\). At any local maximum within this class, all \(d_j\) are equal. The proof allows zero \(d_j\) in the competitor.

In fact \(q>S\), since \(q-S=K-p>0\) by the unit norm and the presence of a second nonzero entry. For \(x>0\) write \(G(x)=\prod_j x/(x+d_j)\). Convolution of the two negative exponential terms, followed by averaging over the positive sum, gives
\begin{equation}\label{eq:foundation-16}
F(b)=\frac{G(p)-G(q)}{p-q},
\end{equation}
with \(F(b)=G'(p)\) at \(p=q\). Formula \eqref{eq:foundation-16} also applies to arbitrary \(p,q,d\) with the stated signs and no norm or sum constraint.

Fix \(p,q\) and the sum of a pair \(d_i,d_j\). Their product \(\eta=d_id_j\) enters through \((x+d_i)(x+d_j)=x^2+(d_i+d_j)x+\eta\). Thus \(\partial_\eta G(x)=-H(x)\) with \(H(x)=G(x)/((x+d_i)(x+d_j))\). Set \(u_k=d_k/(x+d_k)\). For \(x\ge S\),
\[
xH'(x)/H(x)=\sum_k u_k+u_i+u_j-2<0,
\]
because \(\sum_k u_k<\sum_k d_k/x\le1\). It follows that the expression in \eqref{eq:foundation-16} strictly increases with \(\eta\), even at \(p=q\) where its derivative is \(-H'(p)>0\).

Next fix \(d\) and \(p+q\), and increase \(p-q\) while \(q\ge S\). Then \eqref{eq:foundation-16} strictly increases. To verify this, let \(v_j=1-u_j\). Differentiating the product of the factors \(x/(x+d_j)\) three times gives
\[
\frac{x^3G'''(x)}{6G(x)}
 =\sum_j u_jv_j^2-\sum_{i\ne j}u_i v_i u_j+\sum_{i<j<k}u_i u_j u_k
 =\left(1-\sum_j u_j\right)\sum_j u_jv_j+\sum_{i<j<k}u_i u_j u_k>0
\]
for \(x\ge S>0\). The strict inequality uses the presence of at least one positive \(d_j\). The right side of \eqref{eq:foundation-16} is the average of \(G'\) on \([q,p]\). With midpoint fixed this average strictly increases with the half-length, since for \(z>0\) the paired sum \(G'((p+q)/2+z)+G'((p+q)/2-z)\) strictly increases in \(z\) by strict increase of \(G''\).

If some \(d_i\ne d_j\), balance that pair slightly at fixed sum, increasing its product by \(\Delta\eta>0\). This decreases \(\sum_j d_j^2\) by \(2\Delta\eta\). Increase the squared gap \((p-q)^2\) by \(4\Delta\eta\) while fixing \(p+q\) to restore the norm. Both changes increase \eqref{eq:foundation-16} by the preceding arguments, and \(q>S\) continues to hold for a small change. This provides a feasible improvement, proving the claim.

If \(1\le K<\sqrt2\), a positive-volume local maximum in the full problem with \(K\) fixed cannot have a zero shifted coordinate. To see this, both signs must occur at such a section, except at the supporting facet, which is excluded from this assertion. With \(|\kappa|\ge1\) and both signs, there are at least three nonzero coefficients, since two of opposite signs would have absolute sum less than \(1\). Then the uniform bound for the integrand of \eqref{eq:foundation-3} and its first derivatives holds on a full neighborhood, including for derivatives in the zero coordinates. Apply the gradient multiplier relation of Section~\ref{sec:foundation-3} on the full sphere of fixed sum. For a zero index \(i\), the gradient difference gives \(K_{ij}=c\) for each nonzero \(j\), with the definition of \(K_{ij}\) using \(U_i=1\). These integrals converge since there are at least three nonzero factors and the factor \(U_j\). With \(P'=-iP\sum_j b_j U_j\), integration by parts gives
\[
\sum_{j:b_j\ne0} b_jK_{ij}
   =\frac{i}{2\pi}\int u^2P'(u)\,du
   =-\frac{2i}{2\pi}\int uP(u)\,du
   =2F_i=2\mu.
\]
The boundary term vanishes since \(u^2P(u)=O(1/|u|)\). The left side equals \(c\kappa\), so \(\delta=0\). Reflect to \(\kappa=K\ge1\). Equation \eqref{eq:foundation-8} gives \(c>0\). The \(\kappa\ge0\) argument of Section~\ref{sec:foundation-3} on the nonzero support uses \(c>0\), \(\delta\ge0\), both signs, and \(S\ge u+v\) in \eqref{eq:foundation-11}, so it applies here. Therefore there is a singleton negative at an index \(j_0\), with value \(-q\). On increasing any zero coordinate through positive values as a free variable, the density by conditioning on that singleton is \(F=q^{-1}\prod_{j\ne j_0}(1+b_j/q)^{-1}\). Its derivative at the zero coordinate is \(-F/q\). Thus \(\mu=-F/q<0\), contradicting \(\delta=2\mu-Kc=0\).

\subsubsection{The dimension-four right limit and the branch immediately above the facet}\label{sec:foundation-7-2}

For \(n=4\) and \(K\ge1\), a nonfacet positive-volume section has at least two negatives, because with one negative \(-q\), the positive sum would be \(q-K\le0\). If there is exactly one positive, the product bound of Section~\ref{sec:foundation-2} with \(\kappa=-K\) gives \(F^{-1}\ge3p_*+2K+(K^2-1)/(2p_*)\ge2K\). If there are exactly two positive coefficients \(p\ge q>0\), use the cubic \(P_3\) and \(s,w,h,e,A\) from Section~\ref{sec:foundation-6}, now with \(\kappa=-K\). The other entries are nonpositive and their magnitudes may include zeros. For \(p>q\), put \(X=P_3(p)\), \(Y=P_3(q)\). Then \(X-Y=A(p-q)>0\). The elementary square identity
\[
(p^{3/2}-q^{3/2})^2-(X-Y)(p^3/X-q^3/Y)
   =\left(p^{3/2}\sqrt{Y/X}-q^{3/2}\sqrt{X/Y}\right)^2
\]
gives, with \(\rho=\sqrt w/s\le1/2\),
\begin{equation}\label{eq:foundation-17}
\begin{aligned}
F&\le \frac{(s+\sqrt w)^2}{(s+2\sqrt w)A}\\
    &=\frac{(1+\rho)^2}{(1+2\rho)\{2K+s(3-2\rho^2)+(K^2-1)/(2s)\}}\\
    &\le \frac{9}{8(2K+\sqrt{5(K^2-1)})}\le\frac9{16},
\qquad \rho=\sqrt w/s\le1/2.
\end{aligned}
\end{equation}
For the bound, \((1+\rho)^2/(1+2\rho)\) increases to \(9/8\) on \([0,1/2]\), and \(s(3-2\rho^2)+(K^2-1)/(2s)\ge\sqrt{5(K^2-1)}\) by the arithmetic-geometric mean inequality because \(3-2\rho^2\ge5/2\). The one-positive bound can likewise be improved to \(F^{-1}\ge2K+\sqrt{6(K^2-1)}\). Thus the first fraction in the upper bound \eqref{eq:foundation-17} bounds both classes. The bound at \(p=q\) follows by continuity in \(p,q,d_i\) before imposing the constraints. It includes normals with zero shifted coordinates.

For the class with two negatives and three nonnegative entries, Section~\ref{sec:foundation-7-1} forces equal positive entries at a positive local maximum in the class. The resulting form is \((-p,-q,d,d,d)\), up to permutation. In terms of \(z=p+q-K>0\), set
\[
s=K+z,\qquad v=K^2-1,\qquad
 d=z/3,\qquad w=v/2+Kz+2z^2/3,\qquad
 p,q=\tfrac12\left(s\pm\sqrt{2-s^2-2z^2/3}\right).
\]
These formulas express the constraints and give \(w=pq\). For \(1<K<\sqrt2\), the admissible interval is \(0<z\le z_{\max}(K)\), where \(z_{\max}>0\) is the unique solution of \((K+z)^2+2z^2/3=2\). The upper endpoint has \(p=q\), and the omitted endpoint \(z=0\) has zero volume. The norm and \(w>0\) ensure both \(p,q>0\). At \(K=1\) the same formulas give feasible vectors for all sufficiently small \(z>0\).

From \eqref{eq:foundation-16} the density of the family is
\begin{equation}\label{eq:foundation-18}
R_K(z)=\frac{d[3w^2+3wsd+(s^2-w)d^2]}{(w+sd+d^2)^3}.
\end{equation}
Indeed bring \(G(p)-G(q)\) to the common denominator \(((p+d)(q+d))^3\) and use the difference of cubes of \(p(q+d)\) and \(q(p+d)\). Dividing by \(p-q\) gives \eqref{eq:foundation-18}, including the equal case by continuity. Denote its numerator by \(N_K\) and put \(J_K=w+sd+d^2\). At \(K=1\), \eqref{eq:foundation-18} reduces to
\begin{equation}\label{eq:foundation-19}
R_1(z)=\frac{999+1404z+495z^2}{(12+10z)^3}<37/64
 \qquad(z>0).
\end{equation}
The difference \(37(12+10z)^3-64(999+1404z+495z^2)\) is \(69984z+101520z^2+37000z^3\). The limit of \eqref{eq:foundation-19} as \(z\downarrow0\) is \(37/64=C_4\).

If \(U_4>C_4\), a maximizing sequence for \(U_4\) cannot tend to a facet by the bound from \eqref{eq:foundation-13} at \(K=1\). A nonfacet limit attains \(U_4\), and must have three positive entries and two negatives by \eqref{eq:foundation-17} and the one-positive bound, since \(C_4>9/16>1/2\). Section~\ref{sec:foundation-7-1} and \eqref{eq:foundation-19} give a contradiction. The family \eqref{eq:foundation-19} proves the reverse inequality \(U_4\ge C_4\). The same argument using a putative nonfacet point with \(F=C_4\) proves that each nonfacet value is strictly smaller. Thus \eqref{eq:foundation-15} gives \(\lim_{t\downarrow t_f}M_4(t)=37/192\).

For \(1<K<\sqrt2\), the unique \(z\) maximizing \eqref{eq:foundation-18} on its interval is
\[
z_{\mathrm{opt}}(K)=\min\{z_{\max}(K),z_*(K)\},
\]
where \(z_*(K)\) is the unique positive root of the polynomial \(E_K=N_K'J_K-3N_KJ_K'\). Its coefficients in increasing powers of \(z\) are
\begin{equation}\label{eq:foundation-20}
\left(\frac{v^3}{8},\ \frac{Kv^2}{2},\ \frac{v(2v+3)}6,\
 -\frac{4Kv}3,\ -\frac{163v+108}{54},\
 -\frac{200K}{81},\ -\frac{550}{729}\right).
\end{equation}
They follow by substituting the definitions in \eqref{eq:foundation-18} and using \(K^2=v+1\). Division by \(z^2\) gives a strictly decreasing function on \(z>0\) with limits \(+\infty,-\infty\). Since \(R_K'=E_K/J_K^4\), this proves the assertion. Any maximum in the class has \(d_i=d\) by Section~\ref{sec:foundation-7-1}, and the feasible set of the class with \(d_i\ge0\) is compact for \(K>1\). Neither negative magnitude can vanish in its closure since a single negative cannot produce sum \(-K\). A competitor with \(z>0\) gives positive density, so the class maximum stated here exists and has just the indicated permutations.

The endpoint \(z_{\max}\) becomes optimal in this class when \(K\) reaches
\begin{equation}\label{eq:foundation-21}
K_c=\frac{2-3r_c}{\sqrt{2+3r_c^2}},\qquad r_c=4-\sqrt{15}.
\end{equation}
For the check, at \(p=q\) write \(r=d/p\), then \(p=(2+3r^2)^{-1/2}\), \(K=p(2-3r)\), and \(z_{\max}=3pr\). At \(1<K<\sqrt2\), \(0<r<1-\sqrt6/3<1\) and \(K\) strictly decreases with \(r\) by differentiation. Substitution into \eqref{eq:foundation-20} factors \(E_K(z_{\max})\) as
\[
\frac{(1-r)(1+r)^3(r^2-8r+1)}{(2+3r^2)^3}.
\]
The factor determining the sign crosses zero only at \(r_c\) in that interval. Thus the endpoint is optimal exactly for \(K\ge K_c\) within the class.

The following comparisons give a global interval covering the transition \eqref{eq:foundation-21}. Put \(K_0=32/\sqrt{799}\). For \(1<K\le K_0\), take \(u=\sqrt{K^2-1}/K\) and choose \(z=Ku/2\) in \eqref{eq:foundation-18}. Feasibility is \((29/12)u^2+u-1\le0\). The left side increases for \(u\ge0\) and is \(-1/4096\) at \(u=15/32\), the value for \(K=K_0\). Define \(\hat s=1+u/2,\ \hat d=u/6,\ \hat w=u/2+2u^2/3\) and set \(J=\hat w+\hat s\hat d+\hat d^2\), \(N=\hat d[3\hat w^2+3\hat w\hat s\hat d+(\hat s^2-\hat w)\hat d^2]\). By \eqref{eq:foundation-18}, \(K R_K(z)=N/J^3\). Direct expansion gives
\[
8(2+11u/5)N-9J^3
   = \frac{u^3(3u+2)(71u^2+132u+60)}{1620}>0.
\]
Since \(\sqrt5>11/5\), the candidate strictly beats the upper bound in \eqref{eq:foundation-17}.

Next take the feasible family with \(p=q\), writing \(r=d/p\) as in \eqref{eq:foundation-21}, for \(r_l=21/200\le r\le r_h=16/125\). It has \(K=(2-3r)/\sqrt{2+3r^2}\) and \(K R_K(z_{\max})=3r(2-3r)/(1+r)^4\) by \eqref{eq:foundation-16}. To beat \eqref{eq:foundation-17}, it is sufficient to beat its enlarged right side using \(11/5\) in place of \(\sqrt5\). Multiplication by the positive denominators gives the sufficient inequality
\[
264r\sqrt{2-12r+6r^2}>45(1+r)^4-240r(2-3r).
\]
The radicand is positive throughout the specified interval since \(2-12r\ge2-12(16/125)>0\). The squared left side minus the squared right side is the polynomial
\[
\mathcal P(r)=-2025+27000r-39708r^2-258552r^3-457974r^4
                  -329400r^5-121500r^6-16200r^7-2025r^8.
\]
It is strictly concave on \(r>0\) since all coefficients from degree two upward are negative, so its minimum on the interval is at an endpoint. The endpoint numerators \(200^8\mathcal P(r_l)=32964640148176953975\) and \(125^8\mathcal P(r_h)=6163304948476809975\) are positive. The left side before squaring is positive, and therefore exceeds the absolute value of the right side.

The \(K\) corresponding to \(r_h\) is smaller than \(K_0\), as follows by cross multiplication of their squares, with positive difference \(1024(2\cdot125^2+3\cdot16^2)-799(2\cdot125-3\cdot16)^2=184036\). Thus the comparisons cover all
\begin{equation}\label{eq:foundation-22}
1<K\le K_1:=\frac{2-3r_l}{\sqrt{2+3r_l^2}}.
\end{equation}
They force all maximizers to have three positives and two negatives. The maximum is
\[
  \frac{\sqrt{5-K^2}}{6}R_K(z_{\mathrm{opt}}(K)).
\] The maximizing normal is unique up to permutation and follows from the shifted vector above by \(a=t\mathbf1+Lb\). The transition \(K_c\) lies in this interval because \(r_l<r_c<r_h\), checked by squaring \(4-r_l\) and \(4-r_h\) against \(15\), and \(K\) decreases with \(r\).

\subsubsection{Restriction when there are two positive entries in dimension four}\label{sec:foundation-7-3}

For \(1<K<\sqrt2\), any global maximizer with exactly two positives \(p,q\) has three strictly negative coordinates by Section~\ref{sec:foundation-7-1}. Their magnitudes either all agree, or the two larger magnitudes agree. Here is the additional restriction beyond Section~\ref{sec:foundation-6}. Fix \(s,w\) in its notation and vary \(y=d_1d_2d_3\) at fixed negative sum \(h=s+K\) and pairwise-product sum \(e\). For \(p>q\), \(\partial_y F=0\) is the equation \(P_3(p)/p^{3/2}=P_3(q)/q^{3/2}\), whose solution in \(y\) is
\[
y_0=\frac{w}{s+\sqrt w}\left[(s+h)\sqrt w-e+w\right].
\]
This follows by substituting \(P_3(X)=AX+B\) for \(X=p,q\) and solving the linear equation for \(B\). The difference \(P_3(p)/p^{3/2}-P_3(q)/q^{3/2}\) strictly decreases with \(y\). Thus for \(y>y_0\), \(p^3/P_3(p)^2>q^3/P_3(q)^2\), so \(\partial_y F<0\). At \(p=q\), differentiate \(F=p^2(hp^2+2ep+3y)/P_3(p)^2\) to obtain the same sign rule, since its derivative has the sign of \(3p^3+hp^2-ep-3y=3(y_0-y)\).

In fact \(y_0<0\) everywhere in this class. By Cauchy-Schwarz, \(h\le\sqrt3\) and \(s\le\sqrt3-K<K\). With \(\sqrt w\le s/2\) and \(e=(h^2+s^2-1)/2-w\), the square bracket is at most \((s^2-Ks-(K^2-1))/2<0\). Hence \(F\) strictly decreases with the product \(y\) throughout the feasible positive products. At an optimum the magnitudes minimize their product locally at these moments. Three distinct magnitudes allow the product to be decreased by the cubic-root argument of Section~\ref{sec:foundation-6}. If the two smaller magnitudes agree, write them as \(d,d,e'\) with \(e'>d\). For small \(x>0\), replace them by \(d+\alpha(x)+\sqrt{x},\,d+\alpha(x)-\sqrt{x},\,e'-2\alpha(x)\), where \(\alpha(0)=0\) is the small root of \(6\alpha^2-4(e'-d)\alpha+2x=0\). This keeps both moments by expansion. Since \(\alpha'(0)=1/(2(e'-d))\), the derivative of the product \(((d+\alpha)^2-x)(e'-2\alpha)\) at zero is \(d-e'<0\). This excludes a repeated smaller magnitude. These arguments leave the asserted two patterns.

\section{Structure of the maximizing shifted normal}\label{sec:levels}
In Sections~\ref{sec:levels-1}--\ref{sec:levels-3} assume \(n\ge4\) and \(1<K<\sqrt n\). Set \(\kappa=-K\). A global maximum exists by Section~\ref{sec:foundation-1} and is positive because the section parallel to a facet on the vertex side, at \(t<\sqrt{n/N}\), has positive volume. Every positive local maximum considered below therefore has both signs, and at least two strictly negative entries, since a single negative entry cannot have magnitude \(\ge\) \(K>1\). Write \(s\) for the number of nonzero entries. In particular \(s\ge3\).

\subsection{An equation for the coordinate levels}\label{sec:levels-1}

At a fixed positive local maximum \(b\), use the multipliers \(F_i=\mu-cb_i\) and \(\delta=2\mu-\kappa c\) of Section~\ref{sec:foundation-3}. In the Fourier integral, put \(P(u)=\prod_i(1+iub_i)^{-1}\) and \(U_x(u)=(1+iux)^{-1}\) for a real \(x\). Define
\begin{equation}\label{eq:levels-1}
E_b(x)=\frac1{2\pi}\int_{\mathbb R}(-iu)P(u)U_x(u)\,du,\qquad
 D(x)=E_b(x)-\mu+cx.
\end{equation}
These integrals are absolutely convergent and continuous in \(x\), since \(|U_x|\le1\) and \(|uP(u)|=O(|u|^{1-s})\) at infinity. Differentiating the density in \(b_i\) gives \(F_i=E_b(b_i)\). When \(b_i=0\), this is also the ambient derivative: locally the same \(s\ge3\) entries stay bounded away from zero, giving a uniform integrable majorant for \(|uP|\). Thus at a local maximum of \(F\) under the full constraints, stationarity gives \(D(b_i)=0\) for every entry, with the same multipliers since at least two nonzero levels are distinct.

Regard \(E_b(x)\) as a function of \(b,x\), varying the \(s\) nonzero entries of \(b\). For \(x\ne0\) the derivatives are justified by the same bound with the additional factors \(|uU_x|\) or \(|uU_{b_i}|\), uniformly bounded in a neighborhood. Scaling \(b,x\) by the same positive factor \(\alpha\) in \eqref{eq:levels-1} scales \(E_b(x)\) by \(\alpha^{-2}\). Also \(U_x-U_{b_i}=-iu(x-b_i)U_xU_{b_i}\). Consequently, for \(x\ne0\) distinct from all nonzero entries,
\[
x E_b'(x)+\sum_{i:b_i\ne0} b_i\frac{E_b(x)-E_b(b_i)}{x-b_i}=-2E_b(x).
\]
Substitution of \(E_b(x)=D(x)+\mu-cx\) and \(D(b_i)=0\) gives
\begin{equation}\label{eq:levels-2}
xD'(x)+\left(2+\sum_{i:b_i\ne0}\frac{b_i}{x-b_i}\right)D(x)=3cx-\delta.
\end{equation}
For \(x\ne0\) away from those entries, set \(I(x)=|x|^{2-s}\prod_{i:b_i\ne0}|x-b_i|\). It is positive there, with \(xI'/I=2+\sum_i b_i/(x-b_i)\) over the nonzero entries. Thus \((ID)'=(I/x)(3cx-\delta)\). If \(u<v\) are consecutive distinct nonzero levels of the same sign, then \(I D\) tends to zero at both endpoints. The integrand is integrable on \([u,v]\) because zero is outside the interval and the factors are continuous there. Integration gives
\begin{equation}\label{eq:levels-3}
\int_u^v \frac{I(x)}{x}(3cx-\delta)\,dx=0 .
\end{equation}
The weight has a strict constant sign in the open interval. Moreover \(c=\delta=0\) would give \(F=0\) by \eqref{eq:foundation-8}. Hence \eqref{eq:levels-3} implies \(c\ne0\) and \(u<\xi<v\) for \(\xi=\delta/(3c)\). In particular, there is at most one same-sign pair of distinct levels in the entire vector, because such intervals have disjoint interiors.

\subsection{Zero coordinates and multiplicities}\label{sec:levels-2}

Suppose some entry is zero. Then \(D(0)=0\). In \eqref{eq:levels-2} the term \(xD'(x)\) tends to zero as \(x\to0\): for the derivative of \(E_b(x)\), use \(|x|u^2|U_x|^2\le |u|/2\) and pointwise convergence to zero, with \(|uP|\) integrable. The coefficient of \(D(x)\) stays bounded. Taking the limit gives \(\delta=0\). By \eqref{eq:levels-3} there are exactly two nonzero levels, one of each sign. The negative level repeats, so \eqref{eq:foundation-9} gives \(c\le0\), and \eqref{eq:foundation-8} gives \(c<0\) and \(K>\sqrt2\). There must now be at least three negatives, because the sum of two negative magnitudes is at most \(\sqrt2\). Thus \(s\ge4\).

Put \(B=-\sum_i b_i^3\). The exponential tilt in Section~\ref{sec:transition-1} gives \(\mu+cB=KF\). With \(\delta=0\) one has \(\mu=-Kc/2\) and \(F=(2-K^2)c/2\). Hence \(2B=K(3-K^2)\). Also \(|B|\le\max_i |b_i|<1\) by the unit norm and the presence of both signs. The function \(K(3-K^2)\) strictly decreases for \(K>1\) and equals \(-2\) at \(K=2\), so \(K<2\).

Since \(s\ge4\), \(|u|^2|P(u)|\) is integrable and gives an ambient \(C^2\) density in the coefficients locally, by a uniform bound from the same \(s\) nonzero coordinates. It also gives \(D'(0)=c-J_0\) with \(J_0=(2\pi)^{-1}\int u^2P(u)\,du\). Divide \eqref{eq:levels-2} by \(x\) and take \(x\to0\), using \(D(x)/x\to D'(0)\) and \(D'\) continuous. This gives
\begin{equation}\label{eq:levels-4}
c-J_0=\frac{3c}{3-s}>0.
\end{equation}
Two zero entries would give \(Q(e_i-e_j)=2(c-J_0)>0\), contradicting \eqref{eq:foundation-7}. With one zero entry, write the other entries as \(k\) copies of \(-p\) and \(l\) copies of \(d\), where \(p,d>0\) and \(k+l=s\). Use the tangent equal to \(1\) at the zero, \(-d/[k(p+d)]\) on the negative level and \(-p/[l(p+d)]\) on the positive level. Both tangent equations follow by summation. For any two different levels, including zero, the cross Hessian entries are \(-c\) by the gradient difference identity. Consequently, on level-constant tangents, a level of size \(m_x\) and tangent value \(h_x\) contributes \(m_x(m_x+1)(c-J_x)h_x^2\) to \(Q\): the within-level Hessian contributes \(-m_x(m_x+1)J_xh_x^2\), cross terms contribute \(cm_x^2h_x^2\) using zero total tangent sum, and the constraint correction contributes \(cm_xh_x^2\). By \eqref{eq:foundation-9}, the nonzero-level coefficient \((m_x+1)(c-J_x)\) is \(3c\) when \(\delta=0\). Our tangent then has
\[
Q=3c\left(\frac{d^2/k+p^2/l}{(p+d)^2}-\frac{2}{s-3}\right)
  =3c\left(\frac1{s-K^2}-\frac{2}{s-3}\right).
\]
The second equality uses \(kp^2+ld^2=1\) and \(s-K^2=kl(p+d)^2\), the latter by expanding \(K=kp-ld\). The bracket is negative when \(2K^2<s+3\). For \(s\ge5\) that follows from \(K<2\). For \(s=4\), at most three entries are negative and \(K<kp\le\sqrt3\). In dimension four a zero at this stage necessarily leaves \(s=4\), so this case applies. The positive value of \(Q\) rules out the last zero in every dimension \(n\ge4\).

If there are three distinct levels and \(c<0\), the two levels on one side of zero straddle \(\xi\) by \eqref{eq:levels-3}. The one with smaller magnitude has \(\xi/b_i>1\), so the repeat condition \(\delta/b_i\ge3c\) from \eqref{eq:foundation-9} fails at that level. Thus the middle of the three ordered levels has multiplicity one. If \(c=0\), \eqref{eq:levels-3} gives just two levels. For \(c>0\), one can reflect the vector and multipliers to arrange \(\delta\ge0\). Then \eqref{eq:levels-3} forbids two distinct negative levels and \eqref{eq:foundation-9} forbids a repeated negative level. Hence there is exactly one negative in that orientation, and exactly one positive in the original orientation, by \(K>1\). With full support, Section~\ref{sec:four-1} proves that at a local maximum in this one-positive class all negatives agree. Its proof applies to every \(n\ge4\) and \(K\ge1\). This leaves the two-level and three-level patterns in Theorem~\ref{thm:structure}.

The sign of the middle level in the three-level case is the sign of \(\xi\). If \(1<K\le\sqrt2\), \eqref{eq:foundation-8} and \(c<0\) give \(K\delta=2F-(2-K^2)c>0\), so the middle level is negative. If \(K\ge2\), eliminating \(F,\mu\) from \eqref{eq:foundation-8} and the tilt identity \(\mu+cB=KF\) gives
\[
\frac{\delta}{3(-c)}=\frac{K(3-K^2)-2B}{3(K^2-1)}<0 ,
\]
since \(K(3-K^2)\le-2\) and \(B>-1\). Thus the middle level is positive in this range.

\subsection{An exact reduction to one variable for each multiplicity}\label{sec:levels-3}

Let \(k,l\ge1\) be integers with \(k+l=N-1=s\). Let the ordered outer levels be \(-p,d\) repeated \(k,l\) times respectively, and let \(y\) be the middle entry. Write
\[
y_-=\frac{-K-\sqrt{(N-K^2)l/(k+1)}}N,\qquad
 y_+=\frac{-K+\sqrt{(N-K^2)k/(l+1)}}N.
\]
For \(y_-\le y\le y_+\), put
\begin{equation}\label{eq:levels-5}
T=\sqrt{\frac{s(1-y^2)-(K+y)^2}{kl}},\qquad
 p=\frac{K+y+lT}{s},\qquad d=\frac{-K-y+kT}{s}.
\end{equation}
These are the solution of the norm and sum constraints with \(p+d=T\ge0\). To check the domain, set \(u=(K+Ny)/\sqrt{N-K^2}\). Then \(T^2=(N-K^2)(s-u^2)/(Nkl)\), and the ordering is equivalent to \(-lT\le K+Ny\le kT\). Squaring the active inequality on each of \(u\le0\) and \(u\ge0\) gives \(-\sqrt{l/(k+1)}\le u\le\sqrt{k/(l+1)}\). On this interval \(T>0\). Equality at the lower endpoint gives \(y=-p\), and equality at the upper gives \(y=d\). They correspond to the two-level normals with \(l\) and \(l+1\) larger entries, respectively.

Define \(H_{k,l}(y)\) to be zero if \(p\le0\) or \(d\le0\). Then all entries have one weak sign, so the density vanishes. Otherwise define \(m_0=k+l-2\) and
\[
H_0=\binom{m_0}{l-1}\frac{p^{\,l-1}d^{\,k-1}}{(p+d)^{m_0+1}}.
\]
For \(y=0\), set \(H_{k,l}(0)=H_0\). For \(y\ne0\), take \((h,g,L_0)=(d,p,l)\) if \(y<0\) and \((p,d,k)\) if \(y>0\), and set \(w=|y|\). Then
\begin{equation}\label{eq:levels-6}
H_{k,l}(y)=H_0\,\frac{h}{h+w}
 \sum_{i=0}^{L_0-1}
 \binom{L_0-1}{i}\frac{i!(m_0-i)!}{m_0!}
 \left(\frac{(p+d)w}{g(h+w)}\right)^i .
\end{equation}
To derive \eqref{eq:levels-6} for \(y<0\), condition on the exponential with coefficient \(y\). The density at \(v\ge0\) of \(d\sum_{i=1}^l E_i-p\sum_{i=1}^k E_i'\), with all variables independent, is
\[
\frac{e^{-v/d}}{(l-1)!(k-1)!\,d^l p^k}
 \int_0^\infty (v+x)^{l-1}x^{k-1}e^{-x(1/p+1/d)}\,dx.
\]
This integrates the product of the two gamma densities, whose formulas follow by repeated convolution. Expand \((v+x)^{l-1}\), integrate each power of \(x\), and set \(v=wE\). Integration against \(e^{-E}\,dE\) gives \eqref{eq:levels-6}. Reflection gives the formula for \(y>0\).

The sharp density for each \(1<K<\sqrt n\) is the maximum of the functions \eqref{eq:levels-6}, with their endpoints included, because every family in \eqref{eq:levels-5} is feasible and every maximizing vector lies in one of them. Each two-level vector having both signs is an endpoint of at least one family. Therefore Theorem~\ref{thm:middle} is equivalent to strict inequality
\begin{equation}\label{eq:levels-7}
H_{k,l}(y) < \max_{1\le j\le N-1} F\big((a^{(j)}-t\mathbf1)/L\big)
\end{equation}
at all interior points of all these intervals, for the offsets under consideration. Here strictness is required even when the corresponding endpoints tie or are smaller than the finite maximum.

\subsection{Uniform extension through \texorpdfstring{\(119/100\)}{119/100}}\label{sec:levels-4}

Assume \(7/6<K\le K_*:=119/100\). A positive local maximum with just one positive entry has density at most \(1/(2K+\sqrt{6(K^2-1)})<15/56\) by Section~\ref{sec:transition-1} and \(\sqrt{13/6}>7/5\). A feasible witness has two equal negatives \(-p\), four equal positives \(xp\), and \(N-6\) zero entries, where \(p=(2+4x^2)^{-1/2}\) and \(K=(2-4x)/\sqrt{2+4x^2}\). This last function strictly decreases on \(0<x<1/2\). Its squares at \(x=3/40\) and \(9/100\) are \(1156/809>(119/100)^2\) and \(6724/5081<(7/6)^2\), respectively. Thus \(3/40<x<9/100\). The density is \(4x\sqrt{2+4x^2}/(1+x)^5\) by the two-gamma density formula. Using \(\sqrt2>7/5\) and \((109/100)^5<31/20\) makes it greater than \(42/155>15/56\). This excludes the one-positive class at a global maximum.

By Section~\ref{sec:levels-2}, \(c>0\) would force that class. If \(c=0\), \eqref{eq:foundation-8} gives \(\delta=2F/K>0\), \eqref{eq:levels-3} gives only one negative level, and \eqref{eq:foundation-9} forbids repeating that level. This is impossible for \(K>1\). Thus \(c=-C<0\), and \(\delta>0\) follows from \eqref{eq:foundation-8} since \(K<\sqrt2\). If at least three entries are negative, the largest two negative magnitudes are equal. Indeed, a second negative level can only be the singleton of smaller magnitude, by Section~\ref{sec:levels-2}. Write the three largest negative magnitudes as \(p,p,r\). Then \(0<r\le p\), \(2p^2+r^2\le1\), and
\[
B=-\sum_i b_i^3\le B_*=\min\{p,\ 2p^3+r(1-2p^2)\}.
\]
The first bound uses \(p\) times the negative squared sum. The second bounds the cubes left after removing the two largest magnitudes by \(r\) times the remaining squared sum. With \(\tau=\delta/(3C)\), \eqref{eq:transition-1}--\eqref{eq:transition-2} give
\begin{equation}\label{eq:levels-8}
\tau\ge\max\left\{
 \frac{2-K_*^2+K_*p-2p^2}{3(K_*-p)},\
 \frac{K_*(3-K_*^2)-2B_*}{3(K_*^2-1)}
 \right\}.
\end{equation}
For the first bound, \(Kp\le K_*/\sqrt2<1\). For the second, if its numerator is nonpositive use \(\tau>0\). Otherwise use \(K(3-K^2)\ge K_*(3-K_*^2)\) and \(K^2-1\le K_*^2-1\).

The following finite check rules out all triples \((p,p,r)\). For each accepted box choose a positive \(t_0\) no greater than the right side of \eqref{eq:levels-8}. Either verify \(t_0>p\), which violates the repeat condition at \(-p\), or verify both \(S_0=2p+r-K_*>0\) and \(p-r>0\), and the three strict inequalities
\begin{equation}\label{eq:levels-9}
\begin{gathered}
 S_0(ar^2+bp^2)-g t_0>0,\qquad
 2S_0(ar+bp)-g>0,\qquad a+b>0,\\
 a=r(t_0-p),\qquad b=p(t_0-r),\qquad g=pr(p-r)^2 .
 \end{gathered}
\end{equation}
These are the mixed-tangent test \eqref{eq:transition-7} with \(q=p\) and \(K_*\) in place of \(K_b\). The positive sum is at least \(S_0\). The tangent uses one of the two entries \(-p\). Equation~\eqref{eq:transition-3} accounts for repeated levels, including the residual on this level. The resulting strictly positive lower bound contradicts \(Q\le0\).

For independent reimplementation use the dyadic arithmetic rules of Section~\ref{sec:transition-2}, in units of \(2^{-24}\). Start with \([0,71/100]\times[0,3/5]\) rounded outward. At each visit intersect with the order by \(p_{\min}\gets\max(p_{\min},r_{\min})\) and \(r_{\max}\gets\min(r_{\max},p_{\max})\). Discard empty boxes and boxes whose interval lower bound for \(2p^2+r^2\) exceeds \(1\). Compute the upper bound for \(B_*\) as the smaller of the upper bound of \(p\) and the upper bound from \(2(p^2 p)+r\max(0,1-2p^2)\), where the maximum is taken endpointwise. Substitute that upper bound as a point interval into \eqref{eq:levels-8} and use the maximum of its two lower endpoints for \(t_0\). In the first fraction form \(2-K_*^2\) as one rational constant and evaluate the numerator as \((2-K_*^2)+p(K_*-2p)\). Use exact rational constants \(K_*(3-K_*^2)\) and \(3(K_*^2-1)\) in the second fraction. For \eqref{eq:levels-9} test the lower endpoint of each left side. Otherwise bisect the widest interval at the floored dyadic midpoint, breaking ties in favor of \(p\), with both closed children sharing the midpoint and the upper child processed first. The depth cap \(60\) and visit cap \(10^6\) suffice. The check visits 447 boxes with maximum depth 17 and has no unresolved leaf. The companion code includes \texttt{check\_extension.py}.

Therefore every global maximum has exactly two negative entries. Section~\ref{sec:foundation-7-1} equalizes the nonnegative coordinates and positivity makes all of them strict. Section~\ref{sec:transition-3}'s scalar comparison holds on \(1<K<\sqrt2\). Its estimates use \(K>1\), \(s<\sqrt2\) for its variable \(s=K+z\), \(z<\sqrt2-1\), and \(m\ge4\). The endpoint derivative stays positive for \(K>K_c\), giving equal negatives throughout the extension. The resulting two-level normal has \(N-2=n-1\) larger original coordinates and is \(a^{(n-1)}\) up to permutation. This proves both the sharp value and uniqueness up to permutation through \(K_*\).

The preceding level and multiplicity restrictions prove Theorem~\ref{thm:structure}.

\section{The first transition in dimensions at least five}\label{sec:transition}
Put \(K_b=7/6\). Throughout Sections~\ref{sec:transition-1}--\ref{sec:transition-2}, \(1<K\le K_b\), \(\kappa=-K\), and \(b\) maximizes \(F\) over \(\mathcal B_K=\{b:\|b\|_2=1,\ \sum_i b_i=-K\}\). Existence and continuity on this set follow from Section~\ref{sec:foundation-1}.

\subsection{Reduction to two negative coordinates}\label{sec:transition-1}

If a vector has only one weak sign, its continuous density vanishes at zero. If only one entry is negative, of magnitude \(x\), its positive sum would be \(x-K\le0\). If only one entry is positive, of magnitude \(x\), conditioning on that positive exponential and retaining terms through degree two in the resulting product gives
\[
F^{-1}\ge 3x+2K+(K^2-1)/(2x)\ge 2K+\sqrt{6(K^2-1)}.
\]
Section~\ref{sec:foundation-7-2}, from the paragraph defining \(K_0=32/\sqrt{799}\) through \eqref{eq:foundation-22}, gives an explicit five-coordinate feasible witness strictly above \(9/[8(2K+\sqrt{5(K^2-1)})]\), which is larger than the preceding upper bound on \(F\). These witnesses cover the present range since \(K_b<K_1=(2-3\cdot21/200)/\sqrt{2+3(21/200)^2}\). Indeed \(K_1^2=113569/81323>49/36\). Append zero entries to the witness to reach \(N\) coordinates. Therefore \(b\) has at least two entries of each strict sign.

Use the fixed-support identities \eqref{eq:foundation-7}--\eqref{eq:foundation-10}, writing \(\eta=2\mu-\kappa c\) for the multiplier \(\delta\). In the original orientation \(\eta>0\). Indeed, if \(\eta\le0\), reflect \(b\) and use \(\kappa=K,\eta\ge0\). Equation \eqref{eq:foundation-8} then gives \(c>0\). Equation \eqref{eq:foundation-9} excludes a repeated negative level. A tangent on three negative levels with components the cyclic differences of the three magnitudes contradicts \eqref{eq:foundation-10}, since its reciprocal sum \(\sum_i h_i^2/b_i\) is negative. If there are exactly two negatives, \eqref{eq:foundation-11} and the reciprocal estimate following it give a tangent with \(\sum_i h_i^2/b_i\le0\) because the positive sum is at least the total negative magnitude. This also contradicts \eqref{eq:foundation-10}. These cases exhaust the possibilities in the reflected orientation. Back in the original orientation, if \(c\ge0\), the repeat condition and the same three-negative tangent exclude a third negative since \(\eta>0\).

Suppose \(c=-C<0\). Set \(\tau=\eta/(3C)\), \(v=K^2-1\) and \(B=-\sum_i b_i^3\). The cone integral of Section~\ref{sec:foundation-1}, or its version for an arbitrary nonzero normal with area factor \(\|b\|_2^{-1}\), yields the tilting identity
\[
F(b)=\prod_i(1-\lambda b_i)^{-1}F\big((b_i/(1-\lambda b_i))_i\big),\qquad
 |\lambda|\max_i |b_i|<1.
\]
Indeed the original joint exponential density on \(b\cdot x=0,\ x_i\ge0\) is unchanged on that plane by multiplication by \(e^{\lambda b\cdot x}\). The resulting product is the joint density of independent exponentials of rates \(1-\lambda b_i\), times \(\prod_i(1-\lambda b_i)^{-1}\). Under those rates the linear form has coefficients \(b_i/(1-\lambda b_i)\) against rate-one exponentials. The section integral for both joint densities computes the value at zero by the conditioning argument of Section~\ref{sec:foundation-1}. Differentiate at \(\lambda=0\) on the fixed support to get \(\sum_i b_i^2 F_i=-\kappa F\). Using \(F_i=-c b_i+\mu\) and \(c=F+\kappa\mu\) gives
\begin{equation}\label{eq:transition-1}
\frac{F}{C}=\frac{1-K B}{v},\qquad
 \tau=\frac{K(3-K^2)-2B}{3v}.
\end{equation}
For any negative magnitude \(x\) with \(Kx<1\), conditioning on the exponential with coefficient \(-x\) also gives \(F_i\le F/x\), as derived in Section~\ref{sec:facet-1}. Since \(F_i=F/K+C(1/K-x)\), this and \eqref{eq:foundation-8} give
\begin{equation}\label{eq:transition-2}
\tau\ \ge\ h_K(x)=\frac{2-K^2+Kx-2x^2}{3(K-x)}
 \ \ge\ h_{K_b}(x).
\end{equation}
For the second inequality, the derivative of \(h_K(x)\) in \(K\) has numerator \(-(K-x)^2+2x^2-2\) over \(3(K-x)^2\), which is negative for \(0<x<1\).

A repeat negative level of magnitude \(x<\tau\) already contradicts \eqref{eq:foundation-9}. For the remaining case the following lower bound applies to every fixed-support tangent \(h\) that is constant on each positive level:
\begin{equation}\label{eq:transition-3}
\frac{Q(h)}{3C}\ \ge\
 \sum_{b_i<0}(\tau/|b_i|-1)h_i^2-\sum_{b_i>0}(1+\tau/b_i)h_i^2.
\end{equation}
To prove it, split \(h\) into its block means and the residuals of sum zero within each level. Both pieces are tangent. The constrained Hessian has constant entries between any two levels and constant diagonal and off-diagonal entries within a level. Thus the two pieces have zero cross term. The means contribute as in \eqref{eq:foundation-10}. On the residual of a level \(u\) of size \(k\), the coefficient is \(c-J_u=(3c-\eta/u)/(k+1)\) by \eqref{eq:foundation-9}. The positive residuals vanish by hypothesis, and for any repeated negative level the coefficient \(3c-\eta/u=3C(\tau/|u|-1)\) is nonpositive. Replacing its division by \(k+1\) with division by \(1\) can only decrease \(Q\). This proves \eqref{eq:transition-3}.

\subsection{Finite exclusion of a third negative}\label{sec:transition-2}

If there are at least three negative entries, let \(p\ge q\ge r>0\) be the three largest magnitudes, allowing equality. Then
\begin{equation}\label{eq:transition-4}
p^2+q^2+r^2\le1,\qquad
 B\le B_*=\min\{p,\ p^3+(1-p^2)^{3/2},\ p^3+q^3+r(1-p^2-q^2)\}.
\end{equation}
For the first two bounds, use respectively the largest magnitude to bound the sum of all negative cubes by \(p\sum_{b_i<0} b_i^2\), or use the squared norm after removing \(-p\) and \(\sum_j x_j^3\le(\sum_j x_j^2)^{3/2}\) for nonnegative \(x_j\). The third bound follows by using \(r\) times the sum of the remaining squares after removing \(-p,-q\). Positive cubes are subtracted in \(B\).

The interval calculation below supplies a positive \(t_0\le\tau\) on each accepted box and verifies one of the tests (i)-(iv). The lower bound on \(\tau\) is the maximum of the following quantities, discarding the last quantity when \(p\ge6/7\):
\begin{equation}\label{eq:transition-5}
h_{K_b}(q),\qquad \frac{413/216-2B_*}{13/12},\qquad h_{K_b}(p)\quad(p<6/7).
\end{equation}
Here \(q\le1/\sqrt2\) ensures \(Kq<1\). For the middle quantity, a nonpositive lower bound follows from \(\tau>0\). When the numerator is positive, use \eqref{eq:transition-1}, \(K(3-K^2)\ge K_b(3-K_b^2)\), and \(3v\le13/12\).

(i) \(t_0>p\). Then either a level repeats with magnitude less than \(\tau\), or a nonzero tangent on the three negatives has strictly positive right side in \eqref{eq:transition-3}.

(ii) \(t_0>q,\ p\ge5q/4,\ p>q\). If two negatives below the largest repeat, \eqref{eq:foundation-9} gives a contradiction. Otherwise use the tangent with coordinates \((q-r,r-p,p-q)\) on \((-p,-q,-r)\). Its reciprocal average satisfies
\[
\frac{(q-r)^2}{p}+\frac{(p-r)^2}{q}+\frac{(p-q)^2}{r}
 \ \ge\ \frac{(q-r)^2+(p-r)^2+(p-q)^2}{q}.
\]
Subtracting the right side gives \((q-r)(p-q)[p(p-q)-r(q-r)]/(pqr)\ge0\). In fact \(p(p-q)\ge5q^2/16\) and \(r(q-r)\le q^2/4\). Thus \eqref{eq:transition-3} is positive on this nonzero tangent.

(iii) Put \(a=r(t_0-p)\), \(b_0=p(t_0-r)\). Certify
\begin{equation}\label{eq:transition-6}
(q-r)^2qr(t_0-p)+(p-r)^2pr(t_0-q)+(p-q)^2pq(t_0-r)>0.
\end{equation}
This tests \eqref{eq:transition-3} on the same tangent, after multiplying by \(pqr\) and replacing \(\tau\) by \(t_0\). That replacement decreases the right side on a purely negative tangent.

(iv) Use \(s=p+q+r-K_b>0\) and \(p>r\). With \(a,b_0\) as above and \(g=pr(p-r)^2\), certify
\begin{equation}\label{eq:transition-7}
s(ar^2+b_0p^2)-gt_0>0,\qquad 2s(ar+b_0p)-g>0,\qquad a+b_0>0.
\end{equation}
To justify the test, write \(S=\sum_{b_i>0} b_i\ge s\), \(\ell=\sum_{b_i>0} b_i^2/S\ge0\), and \(x=(\ell+r)/(p-r)\). Use the tangent equal to \(b_i/S\) on every positive coordinate, \(x\) on \(-p\), \(-1-x\) on \(-r\), and zero on the other negatives. The two tangent equations follow by summing and by multiplying by the corresponding coordinates. At \(\tau=t_0\), \eqref{eq:transition-3}'s right side is
\[
(t_0/p-1)x^2+(t_0/r-1)(1+x)^2-(\ell+t_0)/S.
\]
Replacing \(S\) by \(s\) decreases it. Multiplication by \(s g>0\) then gives the quadratic in \(\ell\) whose coefficients in increasing order are the three expressions in \eqref{eq:transition-7}, the last multiplied by \(s\). Therefore the right side at \(t_0\) is positive. As a function of \(\tau\) it is affine with constant term \(-\|h\|_2^2<0\). Its slope is positive because it is positive at \(t_0>0\), so it is positive at \(\tau\) as well.

\subsubsection{Interval certificate}\label{sec:transition-2-certificate}

The domain for the certificate is the closed region \(0\le r\le q\le p\le1,\ p^2+q^2+r^2\le1\). Start with \([0,1]^3\), intersect each box with the ordering by replacing its bounds
\[
p_l\gets\max(p_l,q_l,r_l),\quad q_l\gets\max(q_l,r_l),\quad
 q_u\gets\min(q_u,p_u),\quad r_u\gets\min(r_u,q_u,p_u)
\]
using the original endpoints on the right. Discard boxes with an empty interval or a lower bound on \(p^2+q^2+r^2\) greater than \(1\). All interval operations use integer endpoints in units of \(2^{-24}\). Round down for a lower endpoint and up for an upper endpoint after each rational constant, product or quotient. Addition and subtraction use the exact sums and differences of endpoints. Products and quotients use the extreme values on endpoint pairs, and denominators for quotients are strictly positive. For a square take the minimum and maximum endpoint squares, with lower endpoint zero if the interval contains zero.

To form the bound in \eqref{eq:transition-5}, take the least of the three upper bounds from \eqref{eq:transition-4}. For its third term, intersect \(1-p^2-q^2\) with the nonnegative half-line before multiplying by \(r\). For its second term use \(p^2p+(1-p^2)[0,H/2^{24}]\). If \(U\) is the upper integer endpoint of \(1-p^2\), use \(H=\lfloor\sqrt{2^{24}U}\rfloor+1\). Evaluate \eqref{eq:transition-5} using this least upper bound as a point interval in place of \(B_*\), and include the last quantity only when the full box satisfies \(p<6/7\). Take the largest of the lower endpoint integers as \(2^{24}t_0\). Test \(t_0>0\) and check (i), (ii), \eqref{eq:transition-6}, and \eqref{eq:transition-7} in that order using the lower endpoint for each left-minus-right expression. In (iv) also verify \(s>0\) and \(p-r>0\) over the box. These sign conditions use strict endpoint inequalities except for the permitted weak inequality \(4p_l\ge5q_u\) in (ii). If the box is neither discarded nor certified, bisect the widest interval at the floor of its dyadic midpoint in these units, breaking ties in order \(p,q,r\). The two closed children share that midpoint. Process the upper child first. The exact computation visits 6,353 boxes, reaches depth 27, and terminates with every leaf discarded or certified. For independent reimplementation the limits of depth \(60\) and \(10^6\) visits suffice. The companion code includes \texttt{check\_transition.py}.

Thus a third negative would give \(Q(h)>0\) or violate the repeat condition, contrary to maximality. Section~\ref{sec:foundation-7-1} now applies to the two negative entries and all \(m\) remaining nonnegative entries. Its balancing argument forces all \(m\) entries equal, and positive volume forces their common value \(d>0\). Setting \(z=md\) gives the constraints and the divided difference \(R_K\) in Section~\ref{sec:transition-4}. On \(0\le z\le Z_K\), the product \(pq=(K^2-1)/2+Kz+(m+1)z^2/(2m)>0\), and the discriminant in Section~\ref{sec:transition-4} decreases from a positive number to zero, so all these parameters are feasible. At \(z=0\) the density is zero.

\subsection{Scalar uniqueness and the transition}\label{sec:transition-3}

This section assumes \(m\ge4\), \(1<K<\sqrt2\), \(0<z<Z_K\). The scalar definitions are in Section~\ref{sec:transition-4}. Put
\[
A=(K^2-1)/2,\qquad \gamma=(m+1)/(2m),\qquad y=pq/z=K+\gamma z+A/z,\quad
 s=K+z,\quad \rho=2-s^2-2z^2/m.
\]
Use \(U\) uniform on \([-1,1]\) and \(X=(s+\sqrt\rho\,U)/2\). Factoring the original divided difference as the divided difference of \((1+x/(my))^{-m}\) in \(x\in[q,p]\) yields
\begin{equation}\label{eq:transition-8}
R_K(z)=H(y,s,\rho)=\mathbb E[k(y,X)],\qquad
 k(y,x)=y^{-1}(1+x/(my))^{-m-1}.
\end{equation}
Indeed \(d/p=q/(my)\), \(d/q=p/(my)\), and differentiation in \(x\) gives \(-k(y,x)\). The kernel is smooth, and the even power series in \(\sqrt\rho\) gives a smooth extension through \(\rho=0\) since \(\sqrt\rho/(2my+s)<1\) here.

For \(x\in[q,p]\) one has \(y>p\) because \(q-z=K-p>0\). Consequently \(k_y<0\), \(k_x<0\), and \(k_{xx}>0\). At fixed \(y,s\),
\begin{equation}\label{eq:transition-9}
H_\rho=\tfrac1{16}\mathbb E[(1-U^2)k_{xx}],\qquad
 H_{\rho\rho}=\tfrac1{512}\mathbb E[(1-U^2)^2 k_{xxxx}].
\end{equation}
For the first identity, differentiate \(X\) in \(\rho>0\) and integrate \(U k_x\) by parts with antiderivative \((U^2-1)/2\), which vanishes at both endpoints. For the second, integrate \(U(1-U^2)k_{xxx}\) using antiderivative \(-(1-U^2)^2/4\). Both identities extend to \(\rho=0\). Thus \(H_y<0,\ H_s<0,\ H_\rho>0\). Since \(s'=1\) and \(\rho'<0\), \(R_K'(z)<0\) whenever \(y'\ge0\).

We show \(R_K''(z)<0\) wherever \(y'\le0\). Put \(w=-y'\ge0\), so \(y=K+(2\gamma+w)z\ge K+z=s\) and \(y''=2(\gamma+w)/z\). Define \(\alpha=m(y-x)/(my+x)\) and let \(\langle\cdot\rangle\) mean expectation under the probability weight \(k(y,X)/H\). Then
\[
H_y/H=-\langle\alpha\rangle/y,\qquad
 H_{yy}/H\le2\langle\alpha\rangle/y^2,\qquad
 \langle\alpha\rangle\ge m/(2m+1)\ge4/9.
\]
Indeed \(k_y/k=-\alpha/y\), \(0\le\alpha\le1\) and \(\alpha_y\ge0\), so \(y^2 k_{yy}/k=\alpha^2+\alpha-y\alpha_y\le2\alpha\). By symmetry of the endpoints and the decreasing weight, \(\langle X\rangle\le s/2\le y/2\). The function \(x/(my+x)\) is increasing and concave for \(x\ge0\), so \(\langle\alpha\rangle=1-(m+1)\langle X/(my+X)\rangle\ge m/(2m+1)\). Also \(H_{ys}\ge0,\ H_{y\rho}\le0\): differentiate \(k_x=-(m+1)k/(my+x)\) and \(k_{xx}=(m+1)(m+2)k/(my+x)^2\) in \(y\), then use \eqref{eq:transition-9}. These signs and \(\rho''<0\) make the mixed \(y,s\) and \(y,\rho\) terms and the \(H_\rho\rho''\) term nonpositive.

At fixed \(y\), \(|\partial_x^j k|/k=(m+1)\cdots(m+j)/(my+x)^j\) for \(j\ge1\). The even part of \(k(y,X)\) as a function of \(U\) is nondecreasing in \(|U|\) by convexity in \(X\). Hence \(\langle(1-U^2)^j\rangle\le\mathbb E[(1-U^2)^j]\) for \(j=1,2\): the covariance of oppositely ordered functions of \(|U|\) is nonpositive, by expanding the expected product of their differences at two independent values. The uniform moments are \(2/3\) and \(8/15\). Using \eqref{eq:transition-9}, the chain rule in \(s\), and \(m\ge4\) gives
\[
\frac{H_{ss}}H\le\frac{15}{32y^2},\qquad
 \frac{|H_{s\rho}|}H\le\frac{35}{512y^3},\qquad
 \frac{H_{\rho\rho}}H\le\frac{7}{1024y^4}.
\]
For instance \(H_{s\rho}=\frac1{32}\mathbb E[(1-U^2)k_{xxx}]\). All ratios \((m+j)/m\) in these bounds are largest at \(m=4\). We have \(z<\sqrt2-1<5/12\), \(y\ge1\) and \(-\rho'=2(s+2z/m)<13/4\) by \(s<\sqrt2<17/12\). Thus the three possibly positive terms with only \(s,\rho\) derivatives, divided by \(H\), sum to at most
\[
\frac1{y^2}\left[\frac{15}{32}+\frac{13}{2}\frac{35}{512}
                 +\frac{169}{16}\frac{7}{1024}\right]
 <\frac1{y^2}.
\]
The two remaining terms involving \(y''\) and \((y')^2\) sum, after division by \(H\), to at most
\[
-\frac{\langle\alpha\rangle}{y}\left[y''-\frac{2w^2}{y}\right]
 \ \le\ -\frac{2\gamma\langle\alpha\rangle}{z y}
 \ <\ -\frac{16}{15 y^2}.
\]
Here \(y\ge wz\) and \(2\gamma\ge1\). For the strict bound, \(2\gamma\langle\alpha\rangle\ge4/9\) and \(y/z>12/5\) by \(z<5/12\) and \(y\ge1\). The product \((4/9)(12/5)\) equals \(16/15\). This proves strict concavity on the interval where \(y'\le0\).

At \(z=0\), \(K>1\) gives \(p,q>0\) and \(R_K'(0)=1/(pq)=2/(K^2-1)>0\), by first-order expansion of \eqref{eq:transition-8} or the original divided difference. Since \(y'=\gamma-A/z^2\) is increasing, the strict concavity up to its zero and the strict decrease afterward give exactly one maximizer. An interior maximizer exists exactly when the left endpoint derivative at \(Z_K\) is negative, and then it is the only interior zero of \(R_K'\). If that derivative is zero or positive, \(Z_K\) is the unique maximizer.

At \(z=Z_K\) put \(d=z/m\), \(p=q=s/2\), \(r=d/p\). Then \(p=(2+mr^2)^{-1/2}\) and \(K=(2-mr)/\sqrt{2+mr^2}\). From the original formula \(R_K=\mathbb E[G_z'(s/2+\sqrt\rho\,U/2)]\), the endpoint derivative equals \(\partial_z G_z'(p)+G_z''(p)/2+\rho'G_z'''(p)/24\), where the first derivative holds \(p\) fixed. This follows by Taylor expansion and \(\mathbb E U^2=1/3\). The three ratios by \(G_z'(p)>0\), before multiplying by \(1,1/2,\rho'/24\), are
\[
\frac{1-mr}{mpr(1+r)},\qquad
 \frac{(m-1)r-2}{p(1+r)},\qquad
 \frac{6-6(m-1)r+(m-1)(m-2)r^2}{p^2(1+r)^2}.
\]
These follow by differentiating \(G_z'(x)=m d x^{m-1}/(x+d)^{m+1}\). With \(\rho'=-4p(1+r)\) the sign of \(R_K'(Z_K)\) is the opposite of the sign of
\[
P_m(r)=m(m-1)(m-2)r^3-9m(m-1)r^2+18mr-6.
\]
For \(x=mr\) write \(\alpha_m=(m-1)(m-2)/m^2\) and \(\beta_m=(m-1)/m\). The polynomial in \(x\) is \(\alpha_m x^3-9\beta_m x^2+18x-6\) and is strictly increasing on \([0,3/5]\), since its derivative is at least \(18-18(3/5)>0\). At \(x=3/8\) it is negative using \(\alpha_m\le1,\ \beta_m\ge3/4\). At \(x=1/2\) it is positive using \(\alpha_m\ge0,\ \beta_m\le1\). Thus the unique root \(r_m\) in \((0,1/(2m))\) lies in \((3/(8m),1/(2m))\). For the feasible endpoint \(K>1\), \(mr<2-\sqrt2<3/5\). The expression for \(K\) is strictly decreasing in \(r\) on this range since its positive numerator decreases and the denominator increases. At the root it lies strictly between \(1\) and \(7/6\), since
\[
(3/2)/\sqrt{2+1/(4m)}< K_c <13/(8\sqrt2)<7/6
\]
and the first displayed bound exceeds \(1\). Thus the derivative is negative below \(K_c\), zero at \(K_c\), and positive above it. The preceding scalar argument completes the classification.

\subsection{Scalar profile}\label{sec:transition-4}

For \(m=n-1\ge4\) and \(1<K<\sqrt2\), the two-negative class reduces to \eqref{eq:profile-scalar} by the balancing argument in Section~\ref{sec:foundation-7-1}. The derivative tests in Section~\ref{sec:transition-3} show that \(R_K\) has a unique maximizer, at its unique interior critical point for \(1<K<K_c(n)\) and at \(Z_K\) for \(K_c(n)\le K<\sqrt2\). The associated negative magnitudes coincide precisely in the endpoint case. These claims about the two-negative class hold throughout \(1<K<\sqrt2\), since the derivative estimates use \(K>1\), \(K+z<\sqrt2\), and \(m\ge4\).

The tangent argument in Section~\ref{sec:levels-4} extends the classification to \(K=119/100\), giving Theorem~\ref{thm:profile}(ii) and the initial two-level range of part (iii) when \(n\ge5\).

\section{The sharp limit from beyond the facet}\label{sec:facet}
Use the density and fixed-support identities in Sections~\ref{sec:foundation-1} and \ref{sec:foundation-3}. Throughout, \(n\ge4\), \(m=n-1\), \(\varepsilon_0=1/100000\), and \(1\le K\le1+\varepsilon_0\).

\subsection{A bound on local maxima}\label{sec:facet-1}

Consider a local maximum \(b\) of \(F\) on \(\mathcal B_K=\{b:\|b\|_2=1,\ \sum_i b_i=-K\}\) in the region with at least two nonzero coordinates. Assume \(F(b)>1/(2K)\). The density of a sum whose coefficients have one weak sign is continuous and vanishes at zero in this region. Thus \(b\) has both signs. A sole negative coefficient \(-p\) is impossible since the positive entries would sum to \(p-K\le0\). With a sole positive coefficient \(x\), write \(d_j\) for the nonnegative magnitudes of the remaining entries. Conditioning on \(xE_i\) gives \(F^{-1}=x\prod_j(1+d_j/x)\). Keeping terms of degrees zero, one and two in the product, and using \(\sum_j d_j=x+K\) and \(\sum_j d_j^2=1-x^2\), gives
\[
F^{-1}\ge x+(x+K)+\frac{(x+K)^2-(1-x^2)}{2x}
 =3x+2K+\frac{K^2-1}{2x}>2K.
\]
So there are at least two coefficients of each sign.

Write \(\kappa=\sum_i b_i\) and work with the nonzero support held fixed. \eqref{eq:foundation-7}--\eqref{eq:foundation-10} give the gradient multipliers \(F_i=-c b_i+\mu\), with
\begin{equation}\label{eq:facet-1}
c=F+\kappa\mu,\qquad \eta=2\mu-\kappa c,\qquad
 (2-\kappa^2)c=2F+\kappa\eta.
\end{equation}
Here \(\eta\) is the scalar \(\delta\) of Section~\ref{sec:foundation-3}. Every repeated nonzero level \(r\) satisfies \(\eta/r\ge3c\). For any tangent \(h\) (that is, \(\sum_i h_i=\sum_i b_i h_i=0\)) constant within each nonzero level, the constrained second variation satisfies
\begin{equation}\label{eq:facet-2}
Q(h)=3c\|h\|_2^2-\eta\sum_{i:b_i\ne0}\frac{h_i^2}{b_i}\le0.
\end{equation}
Reflection \(b\mapsto-b\) preserves \(F,c\) and reverses \(\kappa,\mu,\eta\). We always set \(h_i=0\) on zero coordinates. For three distinct negative singleton levels \(-r,-u,-v\), we will use the tangent supported on them with entries \((u-v,v-r,r-u)\). Its two tangent equations follow by cancellation and it is nonzero.

In the original orientation \(\kappa=-K\), one has \(\eta>0\). Otherwise reflect to \(\kappa=K,\ \eta\ge0\). Equation \eqref{eq:facet-1} gives \(c>0\) since \(K<\sqrt2\). No negative level can repeat. If there are at least three negatives, the tangent just displayed makes \eqref{eq:facet-2} strictly positive. If there are exactly two negatives \(-u,-v\), \(u>v\), set \(S=\sum_{b_i>0} b_i,\ T=\sum_{b_i>0}b_i^2\). Set \(h_i=b_i/S\) on the positive coordinates and put \(x=(T/S+v)/(u-v)\) and \(-1-x\) on \(-u\) and \(-v\), respectively. Their sum is \(-1\) and their scalar product with the corresponding \(b_i\) is \(-T/S\), so \(h\) is tangent and constant on levels. Weighted Cauchy-Schwarz gives
\[
-\sum_{i:b_i\ne0}\frac{h_i^2}{b_i}
 =\frac{x^2}{u}+\frac{(1+x)^2}{v}-\frac1S
 \ge\frac1{u+v}-\frac1S\ge0
\]
because \(S=u+v+K\). Thus \(Q(h)>0\). Both cases contradict the presence of at least two negatives in this orientation.

Return to \(\kappa=-K,\ \eta>0\). If \(c\ge0\), no negative level can repeat. Three negatives would give a tangent as above with \(Q(h)>0\), so there are exactly two. For \(c<0\) put \(C=-c>0\) and \(\tau=\eta/(3C)\). Equation \eqref{eq:facet-1} gives
\begin{equation}\label{eq:facet-3}
\tau=\frac{2-K^2+2F/C}{3K}>\frac{2-K^2}{3K}.
\end{equation}
A negative level of magnitude \(r<\tau\) cannot repeat, since its repeat condition is \(-\eta/r\ge-3C\). Write \(p=\max_{b_i<0}|b_i|\), and choose an index \(i\) with \(b_i=-p\).

If \(p\le99/100\), use the derivative in the largest negative coordinate. With \(Y=\sum_{j\ne i} b_j E_j\), conditioning gives
\[
F=p^{-1}\mathbb E[e^{-Y/p}\mathbf1_{\{Y\ge0\}}],\qquad
 F_i=\frac{F}{p}-\frac1{p^3}\mathbb E[Y e^{-Y/p}\mathbf1_{\{Y\ge0\}}]\le\frac Fp .
\]
This is an ambient derivative with the other coefficients fixed. The derivative of the integrand is uniformly bounded for \(p\) in any compact positive interval, because \(y e^{-y/p}\) is bounded there for \(y\ge0\). From the first identity in \eqref{eq:facet-1} and the multiplier for \(F_i\) we also have \(F_i=F/K+C(1/K-p)\). Since \(Kp<1\) and \(K>p\), we obtain
\begin{equation}\label{eq:facet-4}
\frac FC\ge\frac{p(1-Kp)}{K-p}.
\end{equation}
Here \((1-Kp)/(K-p)=1-(K-1)(1+p)/(K-p)\ge1-200\varepsilon_0\) since \(K-p\ge1/100\) and \(1+p\le2\). Combining \eqref{eq:facet-3} and \eqref{eq:facet-4},
\[
3K(\tau-p)
 \ge 2-K^2-(3K-2+400\varepsilon_0)p
 \ge 1-3\varepsilon_0-(1+403\varepsilon_0)\frac{99}{100}>0.
\]
All negative magnitudes are therefore less than \(\tau\) and are singleton levels. If there were three, the tangent on them would have \(Q(h)=3C\sum_{i:b_i<0}(\tau/|b_i|-1)h_i^2>0\).

If \(p>99/100\), put \(R=\sqrt{1-p^2}<3/20\). The coordinate of magnitude \(p\) is unique and every other magnitude is at most \(R\). Using \(K\le101/100\) in \eqref{eq:facet-3} gives
\[
\tau>\frac{2-(101/100)^2}{3(101/100)}>\frac3{10}>2R.
\]
All remaining negative levels are singleton. If there were two other negatives of magnitudes \(u,v\), the displayed tangent on \(-p,-u,-v\) would have at least half its squared norm on the latter two positions since
\[
(p-v)^2+(p-u)^2-(u-v)^2=2(p-u)(p-v)\ge0.
\]
Equation \eqref{eq:facet-2} would give \(Q(h)\ge3C(\tau/(2R)-1)\|h\|_2^2>0\). This completes the exclusion of a third negative in every case.

Section~\ref{sec:foundation-7-1} up to and including the pair-balancing argument now applies to the two negative coordinates and the \(m\) nonnegative ones. It keeps both constraints and strictly improves \(F\) when two of the nonnegative coordinates differ, including a pair with one zero. Therefore all \(m\) nonnegative entries are equal to \(d>0\), the positivity following because both signs occur. This proves the local assertion, including at \(K=1\) on the nonfacet region.

\subsection{A witness above the density threshold}\label{sec:facet-2}

For any \(1\le K\le1001/1000\), set \(z=3/100,\ d=1/100,\ s=K+z,\ w=(K^2-1)/2+Kz+2z^2/3\). The two roots \(p\ge q\) of \(X^2-sX+w=0\) are positive and distinct. Indeed \(s,w>0\) and the discriminant is \(2-s^2-2z^2/3\ge2-(1031/1000)^2-2z^2/3>0\). The vector \((-p,-q,d,d,d,0,\ldots,0)\) has norm \(1\) and sum \(-K\). \eqref{eq:foundation-16} or subtraction of the cubes \(p^3/(p+d)^3\) and \(q^3/(q+d)^3\) yields its density
\[
\frac{U}{J^3},\qquad
 U=d[3w^2+3wsd+(s^2-w)d^2],\qquad J=w+sd+d^2.
\]
The following terminating decimals denote exact rationals. Over the stated interval, \(w\ge0.0306,\ s\ge1.03,\ w\le0.0316305,\ s\le1.031\). Thus \(J<0.0421\) and \(2U\ge 2d[3(0.0306)^2+3(0.0306)(1.03)d]=0.0000750924 > (0.0421)^3=0.000074618461\). The omitted numerator term is positive since \(s^2-w=p^2+pq+q^2>0\). Hence \(F>1/2\).

For \(1<K\le1+\varepsilon_0\), a maximum exists by compactness and continuity from Section~\ref{sec:foundation-1}. It is a local maximum with \(F>1/(2K)\) by this witness. Section~\ref{sec:facet-1} now proves the required form. With \(z=md\) the two constraints give \(p+q=K+z\) and \((p-q)^2=2-(K+z)^2-2z^2/m\). The feasible \(z\) with \(d\ge0\) range from \(0\) to the unique positive zero of the discriminant, because \(K^2<2\), the discriminant strictly decreases on \(z\ge0\), and \(pq=(K^2-1)/2+Kz+(m+1)z^2/(2m)>0\) throughout. The density in this family is the divided difference \eqref{eq:foundation-16} of \(G_z(x)=(x/(x+z/m))^m\), including its derivative at equality. The endpoint \(z=0\) gives zero density. These facts prove the scalar maximum formula and its equality statement.

\subsection{Exact right-hand limit in every dimension}\label{sec:facet-3}

Consider an equal-positive two-negative vector with \(K=1\) and \(z=md>0\). Put \(\gamma=(m+1)/(2m)<1\), so \(p+q=1+z,\ pq=z(1+\gamma z)\). Write \(A=d/p,\ B=d/q\) and \(S=A+B\). Then
\[
\frac{d}{pq}=\frac{1}{m(1+\gamma z)}<\frac1m,\qquad
 S=\frac{1+z}{m(1+\gamma z)}\ge\frac1m .
\]
Factoring the difference of the \(m\)-th powers in the divided difference gives, also at \(p=q\) by continuity,
\begin{equation}\label{eq:facet-5}
F=\frac{d}{pq}\sum_{j=1}^m (1+A)^{-j}(1+B)^{-(m+1-j)} .
\end{equation}
For fixed \(S\), the sum in \eqref{eq:facet-5} is convex in \(A\in[0,S]\). Each summand is positive and the second derivative of its logarithm is \(j/(1+A)^2+(m+1-j)/(1+S-A)^2>0\). The sum is symmetric under \(A\mapsto S-A\), so convexity bounds it by its endpoint value \(\sum_{j=1}^m(1+S)^{-j}\le\sum_{j=1}^m(1+1/m)^{-j}\). It follows that
\[
F<C_n:=1-\left(\frac m{m+1}\right)^m,
\]
using the finite geometric sum and \(d/(pq)<1/m\). Conversely, taking this family with \(K=1\) and \(z\downarrow0\) gives feasible nonfacet points with \(p\to1,\ A\to0,\ B\to1/m,\ d/(pq)\to1/m\), so \eqref{eq:facet-5} tends to \(C_n\).

For the upper bound on \(U_n\) of \eqref{eq:foundation-15}, suppose \(U_n>C_n\). A sequence of nonfacet points approaching the supremum has a convergent subsequence. Its limit cannot be a facet, because Section~\ref{sec:foundation-5} bounds every such limiting density by \(C_n\), including along sequences at \(K=1\). At a nonfacet limit the density is continuous, so the sequence yields a local maximum of density \(U_n\). We have \(C_n>1/2\) by \((1+1/m)^m>2\) for \(m\ge2\), from the binomial theorem. Section~\ref{sec:facet-1} implies the equal-positive two-negative form, whose density is strictly less than \(C_n\), a contradiction. Therefore \(U_n=C_n\). If any nonfacet point attained \(C_n\), it too would be a local maximum above \(1/2\), and the same strict inequality rules it out. Finally, \eqref{eq:foundation-15} yields \(M_n(t_f+)=\sqrt n\,C_n/(n-1)!\).

\section{Exclusion of three-level maximizers at intermediate offsets}\label{sec:exclusion}

\begin{lemma}[Exhaustion of the three-level cases]\label{lem:exhaust}
Let \(n\ge5\) and \(119/100<K\le\sqrt{n-2}\). Every three-level candidate for a global maximum is excluded by one of the reductions in Table~\ref{tab:exclusion}. On the finite curvature domains, every feasible stationary point has strictly positive second derivative along its fixed-multiplicity curve. On the remaining large-dimensional domains, the necessary offset and weighted-mean inequalities for a global maximum have no common solution at a physical point.
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:structure}, the shifted vector has full support and a singleton middle value. Keep the original vector if its singleton is negative and reflect it otherwise. Reflection preserves the objective since \(F(-b)=F(b)\) and preserves the norm. It carries the constraint \(\sum b_i=-K\) to \(\sum b_i=K\). Thus write the three values as \(-p,-py,px\) with multiplicities \(k,1,l\), where \(k+l=n\), \(p,x>0\), and \(0<y<1\). Put \(H=k+y^2+lx^2\), \(A=k+y-lx\), and \(K'=A/\sqrt H\), so \(K'=K\) in the original orientation and \(K'=-K\) in the reflected orientation.

In the original orientation \(K<2\) by Theorem~\ref{thm:structure}. Section~\ref{sec:four-1} excludes \(l=1\). If \(k=1\), the two negative magnitudes sum to at most \(\sqrt2\) and strictly exceed \(K\). Sections~\ref{sec:foundation-7-1} and \ref{sec:transition-4} then force both sign groups to be constant at the class maximum because \(K>K_c(n)\). In the reflected orientation \(K>\sqrt2\), again by Theorem~\ref{thm:structure}. The original vector then had at least three negatives, so \(l\ge3\).

\begin{table}[htbp]
\caption{Coverage after the one-positive and two-negative cases are removed. Each row also inherits \(119/100<K\le\sqrt{n-2}\). The checks use closed domains containing the indicated offset ranges.}\label{tab:exclusion}
\small
\begin{tabularx}{\linewidth}{@{}lll>{\raggedright\arraybackslash}Xl@{}}
\toprule
Dimension & Orientation & Multiplicities & Offset bounds & Proof \\
\midrule
\(5\) & Original & \((2,3),(3,2)\) & \(K^2\le3\) & Section~\ref{sec:five} \\
\(5\) & Reflected & \((1,4),(2,3)\) & \(2<K^2\le3\) & Section~\ref{sec:five} \\
\(6\le n\le16\) & Original & \(k,l\ge2\) & \(K^2<4\), \(K^2\le n-2\) & Section~\ref{sec:middle-2} \\
\(6\le n\le16\) & Reflected & \(k\ge1,\ l\ge3\) & \(2<K^2\le n-2\) & Section~\ref{sec:middle-2} \\
\(n\ge17\) & Original & \(2\le k\le19,\ l\ge2\) & \(K^2<4\) & Section~\ref{sec:uniform} \\
\(n\ge17\) & Reflected & \(1\le k\le19,\ l\ge3\) & \(2<K^2<10\) & Section~\ref{sec:uniform} \\
\bottomrule
\end{tabularx}
\end{table}

For finite multiplicities, differentiation at fixed \(K'\) uses \(y\) as local coordinate because \(\partial K'/\partial x=-lD/H^{3/2}<0\), where \(D=k(1+x)+xy+y^2>0\). The normalized stationarity and curvature polynomials therefore test derivatives on a feasible curve. In dimension five the two original small-\(x\) ranges are treated analytically before the six closed rectangles in Section~\ref{sec:five-3}. In dimensions six through sixteen the two substitutions \((x,y)=(u,uv),(uv,u)\) cover both approaches to \((0,0)\). Removing a common power of \(u\) preserves zeros and signs at \(u>0\). Section~\ref{sec:middle-2} gives an additional divided-polynomial test when the rescaled curvature polynomial can vanish at the corner. In both finite regimes, negative \(K'\) gives \(x>k/l\). The direct ranges and the reciprocal substitution \(x=1/u\) cover this entire half-line. Multiplication by a positive power of \(u\) at each physical point preserves the stationarity and curvature signs, and leaves polynomials defined through \(u=0\).

In dimensions \(n\ge17\), Sections~\ref{sec:middle-4} and \ref{sec:uniform-1} give the bounds \(K^2<10\) and \(k\le19\) used in the last two rows. Put \(u=lx\) and \(h=1/l\). The resulting 37 rectangles bound \(u\) away from zero and include every permitted \(h\), extending to the face \(h=0\). In the offset inequalities \(x=uh\) enters without division by \(h\). In the mean inequalities the stationary quotient is cleared with \(J=3(A^2-H)>0\) at physical points. The test for boxes meeting \(x+y=0\) uses a bound that has no \(1/(x+y)\) denominator. The remaining formulas use division by \(x+y\) only when its interval lower bound is positive. Section~\ref{sec:uniform-3} checks the closed cover with these rules.

A feasible stationary point with positive curvature has nearby points of strictly greater volume at the same offset. Failure of any necessary mean inequality also rules out a global maximum. Both exclusions apply even if the candidate equals the largest two-level value.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:middle}]
Theorem~\ref{thm:structure} and Lemma~\ref{lem:exhaust} leave only two-level normals. The zero sum and unit norm give exactly \(a^{(j)}\) up to permutation. Since the maximum is positive and attained, the winning indices in \eqref{eq:branches} give all equality cases.
\end{proof}

Together with the two-negative comparison in Section~\ref{sec:transition-4} and K\"onig's outer theorem \cite[Theorem~1.1]{konig}, this proves the two-level classification in Theorem~\ref{thm:profile}(iii) for all \(K_c(n)\le K<\sqrt n\).

\section{The curvature test in dimension five}\label{sec:five}
Assume \(n=5\), \(N=6\), and \(119/100\le K\le\sqrt3\). Sections~\ref{sec:levels-1}--\ref{sec:levels-2} restrict a positive maximum with three levels to a vector with opposite outer signs and a singleton in the middle. If the singleton is negative and the outer negative level has multiplicity one, there are exactly two negatives. This implies \(K<\sqrt2\), since their magnitudes sum to at most \(\sqrt2\) and the positive sum is strict. Section~\ref{sec:foundation-7-1} and Section~\ref{sec:transition-3} force both sign groups to be constant at a maximum in that class for \(K\ge119/100>K_c\). A negative singleton and just one positive entry are excluded by Section~\ref{sec:four-1}, which applies to this sign stratum in every dimension \(n\ge4\).

For the remaining cases, use the vector itself if its singleton is negative and reflect it otherwise. Write \(K'\) for minus the sum in that orientation. The vector then consists of \(k\) copies of \(-p\), one entry \(-py\), and \(l\) copies of \(px\), where \(k+l=5\), \(p>0\), \(x>0\), \(0<y<1\). For the original orientation \(K'=K\), the cases left are \((k,l)=(2,3),(3,2)\). For the reflected orientation \(K'=-K\), Section~\ref{sec:levels-2} shows that this sign of the original singleton is possible only for \(K>\sqrt2\). There are at least three negatives in the original orientation, so \(l\ge3\) in the reflected orientation. It leaves \((k,l)=(1,4),(2,3)\).

\subsection{Derivative polynomials}\label{sec:five-1}

Write
\[
H=k+y^2+lx^2,\quad A=k+y-lx,\qquad
 D=k(1+x)+xy+y^2,\quad V=k(1-y)+l(x^2+xy).
\]
Then \(p=H^{-1/2}\) and \(K'=A/\sqrt H\). The partial derivative of \(K'\) with respect to \(x\) is \(-lD/H^{3/2}<0\). The derivative with respect to \(y\) is \(V/H^{3/2}\). We can therefore use \(y\) as a local parameter at fixed \(K'\), with \(x'=V/(lD)\). Write \(\mathcal D=V\partial_x+lD\partial_y\). By \eqref{eq:levels-6}, with \(m_0=k+l-2=3\),
\[
\begin{split}
 F&=\binom{m_0}{l-1}\sqrt H\, B/C,\\
 B&=x^k \sum_{i=0}^{l-1}
 \binom{l-1}{i}\frac{i!(m_0-i)!}{m_0!}\big((1+x)y\big)^i(x+y)^{l-1-i},
 \qquad C=(1+x)^{k+l-1}(x+y)^l .
 \end{split}
\]
The first derivative at fixed \(K'\) has the sign of \(2H[(\mathcal D B)C-B\mathcal D C]+BC\mathcal D H\), since \(\sqrt H,C,lD\) and the binomial factor are positive. The exact polynomial identity for this expression is
\begin{equation}\label{eq:five-1}
2H[(\mathcal D B)C-B\mathcal D C]+BC\mathcal D H
 =c_{kl}x^{k-1}(1+x)^3(x+y)^{l-1}(y-1)H P_{kl},
\end{equation}
with \((c_{14},c_{23},c_{32})=(8,4,-4)\) and
\[
\begin{split}
 P_{14}={}&2x^7(y+1)-3x^6 y^2+4x^6y-3x^6
          -18x^5(y^2+y)-45x^4 y^2+24x^2y^3+4x(y^4+y^3)-y^4,\\
 P_{23}={}&x^6-3x^5y-6x^5-18x^4y+3x^4+15x^3y+30x^2y^2
               +6xy^3-4y^3,\\
 P_{32}={}&3x^4-6x^3-16x^2y+x^2-4xy^2+4xy+6y^2 .
 \end{split}
\]
Thus every stationary point has \(P_{kl}=0\). At that point the second derivative of \(F\) along the curve has the sign of \(c_{kl}(y-1)\mathcal D P_{kl}\), because the other derivative factors are positive and the terms differentiating those factors vanish. Define \(W_{23}=\mathcal D P_{23}\), \(W_{32}=\mathcal D P_{32}\), and
\begin{equation}\label{eq:five-2}
W_{14}=\frac{\mathcal D P_{14}-32(x+1)P_{14}}{1-y}.
\end{equation}
The last quotient is polynomial, as can be verified by evaluation of the numerator at \(y=1\). On \(P_{14}=0,\ 0<y<1\), \(W_{14}\) and \(\mathcal D P_{14}\) have the same sign. The required curvature signs at a stationary point are therefore \(W_{14}<0\), \(W_{23}<0\), and \(W_{32}>0\). These certify strict local minima along the fixed-multiplicity curves. A tangent that splits equal entries leaves those curves, so the sign test concerns only the displayed one-parameter variation. Polynomial expansion with rational coefficients verifies \eqref{eq:five-1} and the divisibility in \eqref{eq:five-2}.

\subsection{Small positive \texorpdfstring{\(x\)}{x}}\label{sec:five-2}

In the original orientation for \((3,2)\) and \(0<x\le1/16\), write
\[
P_{32}=x^2(1-6x+3x^2)+4xy(1-4x)+y^2(6-4x)>0.
\]
For \((2,3)\) and \(0<x\le1/400\), \(P_{23}=0\) gives
\[
(4-6x)y^3=(3-6x+x^2)x^4+(15-18x-3x^2)x^3y+30x^2y^2 .
\]
Consequently \(y^2\ge3x^3\), since the second coefficient on the right exceeds \(12\), all terms on the right are positive, and \(4-6x\le4\). It follows that \(x^2/y\le1/30\) from \(\sqrt x/\sqrt3\le1/(20\sqrt3)<1/30\). From the explicit \(P_{23}\), after discarding negative terms in each partial derivative,
\[
\begin{split}
 (P_{23})_x/y^2 &\le 2x^2+4+45/30+60x+6y<12,\\
 (P_{23})_y/y^2 &\le 5+60/30+18x-12<-49/10 .
 \end{split}
\]
Since \(0<V<21/10\) and \(lD\ge6\), one obtains \(W_{23}/y^2<(21/10)12-6(49/10)<0\). This settles both small-\(x\) limits.

\subsection{Exact sign certificate on compact rectangles}\label{sec:five-3}

For \(K'>0\), \(x<(k+1)/l\) follows from \(A>0\) and \(y<1\). For \(K'<0\), one has \(x>k/l\). Split this latter range into \(x\le1\) and \(x\ge1\), using the variable \(z=1/x\) on \(x\ge1\). The table gives rectangles for the remaining tests. In the last column \(+\) and \(-\) mean strictly positive and strictly negative.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lXXX@{}}
\toprule
\(k,l\) & Orientation & Variable and interval & Required sign of \(W_{kl}\) \\
\midrule
\(2,3\) & Original & \(x\in[1/400,1]\) & \(-\) \\
\(3,2\) & Original & \(x\in[1/16,2]\) & \(+\) \\
\(1,4\) & Reflected & \(x\in[1/4,1]\) & \(-\) \\
\(1,4\) & Reflected & \(z\in[0,1]\) & \(-\) \\
\(2,3\) & Reflected & \(x\in[2/3,1]\) & \(-\) \\
\(2,3\) & Reflected & \(z\in[0,1]\) & \(-\) \\
\bottomrule
\end{tabularx}
\end{center}

Each rectangle has \(y\in[0,1]\). Retain only points where \(P_{kl}=0\), \(A\ge0\) in the original orientation or \(A\le0\) in the reflected orientation, and \(\alpha H\le A^2\le 3H\), with \(\alpha=(119/100)^2\) in the original orientation and \(\alpha=2\) in the reflected orientation. In reciprocal coordinates replace \(A,H\) by \(z(k+y)-l,\ z^2(k+y^2)+l\), and replace each polynomial \(R=P_{kl},W_{kl}\) by \(z^{\deg_x R}R(1/z,y)\). This reverses its coefficients in its first variable, preserves the sign for \(z>0\), and allows use of the compact rectangle including \(z=0\).

Use outward-rounded dyadic intervals in units of \(2^{-48}\), with the rules in Section~\ref{sec:transition-2} applied at this precision and all initial intervals rounded outward. Expand \(P_{kl},W_{kl}\) from \eqref{eq:five-1}-\eqref{eq:five-2}. Evaluate \(A,H\) by the displayed expressions and \(P_{kl},W_{kl}\) using nested Horner evaluation, first in \(y\) for each coefficient in \(x\) or \(z\), then in \(x\) or \(z\). Squares use the true interval endpoint-square bounds as in Section~\ref{sec:transition-2}. Discard any box where the wrong sign of \(A\) is strict throughout, the lower bound on \(A^2\) exceeds the upper bound on \(3H\), the upper bound on \(A^2\) is below the lower bound on \(\alpha H\), or the enclosure of \(P_{kl}\) excludes zero. Accept any other box where the enclosure of \(W_{kl}\) has the strict sign from the table. Otherwise bisect the widest interval at the floored dyadic midpoint, breaking ties in favor of the first variable. Both children are closed and share the midpoint. Process the upper child first. The exact checks finish within depth \(60\) and \(10^6\) visits per rectangle, with every leaf discarded or accepted. In table order the visit counts are \(4047,595,19,55,1,367\) and the maximum depths are \(25,16,5,7,0,17\). The companion code includes \texttt{check\_dimension\_five.py}.

Thus no feasible three-level configuration in the specified dimension and range is a maximizing vector. Every maximum is achieved by an \(a^{(j)}\) up to permutation, and each permutation of each \(a^{(j)}\) achieving the finite maximum is a maximizer. This argument covers equality of any finite-branch values.

\section{Curvature and mean inequalities}\label{sec:middle}
Throughout, \(n\ge6\) is an integer and \(119/100<K\le\sqrt{n-2}\).

\subsection{Patterns and a polynomial curvature test}\label{sec:middle-1}

By Sections~\ref{sec:levels-1}--\ref{sec:levels-2}, any three-level global maximizer has full support and opposite outer signs. Reflect the vector if needed to make its singleton negative. Write \(K'=K\) in the original orientation and \(K'=-K\) in the reflected orientation. In the chosen orientation the three groups are \(k\) entries \(-p\), one entry \(-py\), and \(l\) entries \(px\), with \(k+l=n\), \(p>0\), \(x>0\), and \(0<y<1\).

\begin{itemize}
\item In the original orientation, \(l=1\) is excluded by Section~\ref{sec:four-1}, which holds in all \(n\ge4\). If \(k=1\), the two negative magnitudes sum to at most \(\sqrt2\), so \(K<\sqrt2\). Section~\ref{sec:foundation-7-1} and Sections~\ref{sec:transition-3}--\ref{sec:transition-4} force equal negative magnitudes at a maximum in that class because \(K>119/100>7/6>K_c\). The remaining pairs are \((k,l)=(k,n-k)\) for \(2\le k\le n-2\).
\item In the reflected orientation, Section~\ref{sec:levels-2} gives \(K>\sqrt2\). There were at least three negatives before reflection, since their sum in magnitude is strictly greater than \(K\). Hence the pairs are \((k,l)=(k,n-k)\) for \(1\le k\le n-3\).
\end{itemize}

Put
\[
H=k+y^2+lx^2,\quad A=k+y-lx,\quad
 D=k(1+x)+xy+y^2,\quad V=k(1-y)+lx(x+y),\quad
 \mathcal D=V\partial_x+lD\partial_y .
\]
The two constraints give \(p=1/\sqrt H\) and \(K'=A/\sqrt H\). The partial derivatives of \(K'\) in \(x,y\) are \(-lD/H^{3/2}\) and \(V/H^{3/2}\), respectively, by differentiation. As \(D>0\), the implicit function theorem gives \(x\) locally as a smooth function of \(y\) at fixed \(K'\), with \(x'=V/(lD)\). Its derivative operator is \(\mathcal D/(lD)\). This curve lies in the feasible set, with fixed multiplicities and strict signs in a neighborhood.

Let
\begin{equation}\label{eq:middle-1}
\begin{split}
 B&=\sum_{i=0}^{l-1}\frac{\binom{l-1}{i}}{\binom{k+l-2}{i}}
                 ((1+x)y)^i(x+y)^{l-1-i},\qquad T=(1+x)(x+y),\\
 U&=2T(kVB+x\mathcal D B)
    -2xB\big((k+l-1)V(x+y)+l(V+lD)(1+x)\big)
    +2lxBT(x+y).
\end{split}
\end{equation}
\eqref{eq:levels-6} gives \(F=\binom{k+l-2}{l-1}\sqrt H\,x^k B/
[(1+x)^{k+l-1}(x+y)^l]\) in either orientation. The identity \(xV+yD=(x+y)H\) gives \(\mathcal D H=2l(x+y)H\). Differentiating \(F\) at fixed \(K'\) then gives
\begin{equation}\label{eq:middle-2}
\frac{dF}{dy}
 =\frac{\binom{k+l-2}{l-1}\sqrt H\,x^{k-1}}
 {2lDT(1+x)^{k+l-1}(x+y)^l}\,U .
\end{equation}
The prefactor in \eqref{eq:middle-2} is strictly positive. Form \(P\) by exact polynomial division of \(U\) by \(y-1\), followed by multiplication by the positive least common denominator of the coefficients and division by the positive gcd of the resulting integer coefficients. The certificate checks that the remainder is zero. A stationary point satisfies \(P=0\). At a stationary point \(d^2F/dy^2\) has the sign of \((y-1)\mathcal D P\) by differentiating \eqref{eq:middle-2}. For \(k\ne1\) set \(W=\mathcal D P\). For \(k=1\) use
\begin{equation}\label{eq:middle-3}
W=\frac{\mathcal D P-2l^2(x+1)P}{1-y}.
\end{equation}
The certificate checks exact divisibility in \eqref{eq:middle-3}. At \(P=0\) the signs of \(W\) and \(\mathcal D P\) agree. Consequently \(W<0\) rules out a stationary point as a maximum.

\subsection{Exact certificate}\label{sec:middle-2}

The test is \(W<0\) at all feasible zeros of \(P\) in the pairs of Section~\ref{sec:middle-1}. The following table generates the entire list of rectangles. The second variable \(v\) ranges over \([0,1]\) in each row. The symbol \(\alpha\) denotes the lower bound on \(A^2/H\).

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}ll>{\raggedright\arraybackslash}Xl@{}}
\toprule
Orientation & Pair condition & Coordinates and interval & \(\alpha\) \\
\midrule
Original & All & \(x=u,\ y=uv,\ u\in[0,1]\) & \((119/100)^2\) \\
Original & All & \(x=uv,\ y=u,\ u\in[0,1]\) & \((119/100)^2\) \\
Original & \(k+1>l\) & \(x=u,\ y=v,\ u\in[1,(k+1)/l]\) & \((119/100)^2\) \\
Reflected & \(k<l\) & \(x=u,\ y=v,\ u\in[k/l,1]\) & \(2\) \\
Reflected & All & \(x=1/u,\ y=v,\ u\in[0,\min(1,l/k)]\) & \(2\) \\
\bottomrule
\end{tabularx}
\end{center}

Indeed \(A>0\) in the original orientation gives \(x<(k+1)/l\). For \(x\le1\) use the first row when \(y\le x\), and the second when \(x\le y\). In the reflected orientation \(A<0\) gives \(x>k/l\). The direct and reciprocal rows cover \(x\le1\) and \(x\ge1\), respectively.

For each row with \(x,y\) finite, substitute the displayed \(x,y\) into \(A,H\). For the reciprocal row instead use \(A=u(k+v)-l,\ H=u^2(k+v^2)+l\), which scale the original \(A,H\) by \(u,u^2\). On the direct rows keep \(P,W\) unchanged. On the reciprocal row, replace each polynomial \(R=P,W\) by \(u^{\deg_x R}R(1/u,v)\), which reverses its first-variable coefficients. On either of the first two rows, divide the substituted \(R\) by \(u^{d_R}\), where \(d_R=\min\{i+j:[x^iy^j]R\ne0\}\). Thus \(x^iy^j\) becomes \(u^{i+j-d_R}v^j\) on the first row and \(u^{i+j-d_R}v^i\) on the second. In each transformation the zeros of \(P\) and sign of \(W\) are preserved for the actual points, where \(u>0\). Write \(\widehat P,\widehat W\) for the resulting polynomials.

On the first row with \(k=2\), form \(J=v\widehat W-l^2\widehat P\). Verify by expansion that \(J(0,v)\) is a single monomial \(c_0v^l\) with \(c_0<0\). Form \(J_*=(J-c_0v^l)/u\) by exact polynomial division. At a feasible zero of \(\widehat P\) with \(J_*<0\), one has \(v\widehat W=c_0v^l+uJ_*<0\). Here \(u>0,v>0\), so this is another test for \(W<0\). The division and the test cover the closed-box limit \(x,y\to0\) with \(y/x\to0\).

Use the dyadic rules of Section~\ref{sec:transition-2} with units of \(2^{-48}\). Round all rational constants and initial intervals outward. Evaluate \(A,H\) in their formula forms, using endpoint-square bounds. Evaluate \(\widehat P,\widehat W,J_*\) by nested Horner evaluation of the expanded integer coefficient arrays, first in \(v\) and then in \(u\), from highest exponent to zero. Use this procedure for each rectangle:

\noindent\textbf{1.} Discard a box if the enclosure of \(A\) has strict sign opposite to its orientation, the lower bound of \(A^2\) exceeds the upper bound of \((n-2)H\), the upper bound of \(A^2\) is less than the lower bound of \(\alpha H\), or the enclosure of \(\widehat P\) excludes zero.

\noindent\textbf{2.} Accept a surviving box if the upper bound of \(\widehat W\) is negative, or, where \(J_*\) is defined, if its upper bound is negative.

\noindent\textbf{3.} Otherwise bisect the wider interval at its floored dyadic midpoint, breaking ties in favor of \(u\). Use two closed children sharing the midpoint and visit the upper child first. Use depth cap \(44\) and visit cap \(300000\) per rectangle. An unresolved leaf is a failure.

The script \texttt{check\_middle.py} implements these instructions. For each integer \(6\le n\le16\), all \(4n-11\) rectangles pass, for 363 rectangles in total. The division tests and box procedure use exact rational polynomial operations and outward-rounded dyadic integer interval arithmetic. Together they give strictly positive curvature at every feasible stationary point in the tested pairs. Thus no three-level vector maximizes, and every maximizing normal is a permutation of a two-level normal. Each index attaining the finite maximum gives maximizers by definition, including every index at a tie.

\subsection{A necessary inequality uniform in both multiplicities}\label{sec:middle-3}

Let a positive local maximum have the three-level form of Section~\ref{sec:middle-1} and \(c<0\) as in Section~\ref{sec:levels-2}. Its stationary ratio \(\xi=\delta/(3c)\) satisfies \(\xi=-p z_0\), where \(z_0\) is the mean of \(z\in[y,1]\) with density proportional to
\[
z^{-n}(1-z)^k(z-y)(x+z)^l .
\]
This is \eqref{eq:levels-3} on \([-p,-py]\), with integration variable \(-pz\). Use a tangent with value \(1\) on the singleton, value \(-(x+y)/(k(1+x))\) at each \(-p\), and value \(-(1-y)/(l(1+x))\) at each \(px\). Its coordinate sum and its scalar product with \(b\) are zero by substitution. \eqref{eq:foundation-10} gives \(Q/(3c)\ge0\) at the maximum, where, on substituting \(\xi=-pz_0\),
\begin{equation}\label{eq:middle-4}
\frac{Q}{3c}
 =1-z_0/y+(1-z_0)\frac{(x+y)^2}{k(1+x)^2}
            +(1+z_0/x)\frac{(1-y)^2}{l(1+x)^2}.
\end{equation}

Set \(e=1-y,\ \rho=ex/(x+y)\), and
\[
a=\frac{(x+y)^2}{k(1+x)^2},\qquad
 b_0=\frac{e(1+y/x)}{l(1+x)^2},\qquad L_0=\max(l-4,0)\rho.
\]
Substitute \(z=y/(1-ew)\) with \(0\le w\le1\). The density for \(w\) in the mean defining \(z_0\) is proportional to \(w(1-w)^k(1-\rho w)^l/(1-ew)^3\), using \(dz/dw=ye/(1-ew)^2\). The integrand in \eqref{eq:middle-4} becomes \(e[-w+a(1-w)+b_0(1-\rho w)]/(1-ew)\). Thus the sign in \eqref{eq:middle-4} is the sign of
\[
a+b_0-(1+a+\rho b_0)\,\mathbb E[W_0],
\]
where \(W_0\) has density proportional to \(w(1-w)^k(1-\rho w)^l/(1-ew)^4\). Its density divided by the density proportional to \(w(1-w)^{k+L_0}\) is strictly increasing on \((0,1)\). Indeed the logarithmic derivative of the ratio is
\[
\frac{L_0}{1-w}-\frac{l\rho}{1-\rho w}+\frac{4e}{1-ew}>0.
\]
Here \(0<\rho<e<1\), so \(4e/(1-ew)>4\rho/(1-\rho w)\). If \(l\le4\) this suffices directly. If \(l>4\), use \(L_0=(l-4)\rho\) and \(1/(1-w)\ge1/(1-\rho w)\). For a variable \(Z\) with density proportional to \(w(1-w)^{k+L_0}\) and density ratio \(R\), the mean difference is \(\operatorname{Cov}(Z,R(Z))>0\). The covariance is half the expectation of \((Z-Z')(R(Z)-R(Z'))>0\) for two independent copies, almost surely. The mean of \(Z\) is \(2/(k+L_0+3)\) by integration by parts. The nonnegative sign in \eqref{eq:middle-4} therefore requires
\begin{equation}\label{eq:middle-5}
2<(k+L_0+1)a+(k+L_0+3-2\rho)b_0 .
\end{equation}
In particular, when \(k\ge2\), the three-level local maximum is excluded if
\begin{equation}\label{eq:middle-6}
1-y\le \min\!\left\{\frac18,\ \frac{k}{8l},\
                         \frac{l x(1+x)}{8(k+3)}\right\}.
\end{equation}
Indeed \(L_0\le le\le k/8,\ a\le1/k,\ b_0\le e/[l x(1+x)]\le1/[8(k+3)]\). The right side of \eqref{eq:middle-5} is at most \(1+1/8+1/k+9/64<2\). Inequality \eqref{eq:middle-5} gives a multiplicity-dependent region that can be discarded without evaluating any curvature polynomial.

\subsection{An all-dimensional upper offset range}\label{sec:middle-4}

This section applies to every \(n\ge5\) and \(1<K<\sqrt n\). Orient a positive three-level maximum as in Section~\ref{sec:middle-1}, and let \(B_0=-\sum_i b_i^3=p^3(k+y^3-lx^3)\) in this orientation. Since \(K'=-\sum_i b_i\), the tilt identity of Section~\ref{sec:transition-1} is \(\mu+cB_0=K'F\). It holds in either orientation by reflection. \eqref{eq:foundation-8} is \((2-K'^2)c=2F-K'\delta\), and \(\delta=2\mu+K'c\). Substitution of \(2\mu=\delta-K'c\) in the tilt gives
\[
(1-K'^2)\delta=\bigl(K'(3-K'^2)-2B_0\bigr)c .
\]
Since \(\delta/(3c)=-pz_0\) with \(y<z_0<1\) by the same-sign integral, this yields
\begin{equation}\label{eq:middle-7}
pz_0=\frac{K'(3-K'^2)-2B_0}{3(K'^2-1)},\qquad
 z_0=\frac{A(3H-A^2)-2(k+y^3-lx^3)}{3(A^2-H)}.
\end{equation}
The second expression uses \(p=H^{-1/2}\).

If \(K\ge2\), the singleton is positive before reflection by Section~\ref{sec:levels-2}, hence \(K'=-K\). In this orientation
\[
B_0\le p^3(k+y^2)<p,\qquad
 1= p^2(k+y^2)+\frac{(K+p(k+y))^2}{l},\qquad
 p^2<\frac{1-K^2/l}{k}.
\]
The first inequality uses \(y^3\le y^2\) and \(p^2(k+y^2)<1\). The second is the sum and norm constraints, and it implies the last inequality as \(p>0\). From \eqref{eq:middle-7} and \(z_0<1\),
\begin{equation}\label{eq:middle-8}
\frac{K(K^2-3)}{3K^2-1}<p<1.
\end{equation}
Indeed \(K(K^2-3)=3(K^2-1)pz_0+2B_0<(3K^2-1)p\). The second strict inequality uses at least two nonzero entries and norm one. This also gives the multiplicity restriction
\begin{equation}\label{eq:middle-9}
k<\left(1-\frac{K^2}{l}\right)
    \frac{(3K^2-1)^2}{K^2(K^2-3)^2}.
\end{equation}

To improve \eqref{eq:middle-8}, compare the density in Section~\ref{sec:middle-3} defining \(z_0\) to the density proportional to \((1-z)^k(z-y)\) on \([y,1]\). The ratio of the densities is proportional to \(z^{-n}(x+z)^l\). Its logarithmic derivative \(-n/z+l/(x+z)\) is strictly negative. The covariance argument of Section~\ref{sec:middle-3}, with the reversed inequality, gives
\[
z_0<y+\frac{2(1-y)}{k+3}\le\frac{1+y}{2}.
\]
The mean in the first comparison follows by translating and rescaling to \([0,1]\). Put \(r_l=\sqrt{1-K^2/l}\), which is real and strictly positive by the sum and norm constraints above. They also give \(p<r_l/\sqrt{k+y^2}\). Write \(J=3(K^2-1)\). If \(k\ge2\), the bounds \(pz_0<r_l/\sqrt2\) and \(B_0<r_l^3/\sqrt2\) follow from \(z_0<1\) and \((k+y^3)/(k+y^2)^{3/2}\le1/\sqrt k\). Thus \eqref{eq:middle-7} implies
\begin{equation}\label{eq:middle-10}
\sqrt2 K(K^2-3)<r_l(J+2r_l^2).
\end{equation}
If \(k=1\), the same identity shows that \(K(K^2-3)=Jpz_0+2B_0\) is strictly less than \(r_l\) times
\[
G(y)=J\,\frac{1+y}{2\sqrt{1+y^2}}
           +2r_l^2\,\frac{1+y^3}{(1+y^2)^{3/2}}.
\]
Differentiation gives
\[
G'(y)=\frac{1-y}{(1+y^2)^{5/2}}
        \left(\frac{J(1+y^2)}2-6 r_l^2 y\right)\ge0.
\]
The inequality uses \(K\ge2\), \(J\ge6\), \(r_l^2\le1\), and \(1+y^2\ge2y\). Thus \(G(y)\le G(1)=(J+2r_l^2)/\sqrt2\), proving \eqref{eq:middle-10} also for \(k=1\).

For \(K^2\ge n-1\), a reflected three-level maximizer is impossible because \(K^2<l\le n-1\). Otherwise \(r_l\le r=\sqrt{1-K^2/(n-1)}\). Since \(u\mapsto u(J+2u^2)\) is increasing for \(u\ge0\), \eqref{eq:middle-10} excludes all three-level maximizers whenever
\begin{equation}\label{eq:middle-11}
\sqrt2 K(K^2-3)\ \ge\ r\bigl(3(K^2-1)+2r^2\bigr).
\end{equation}
In particular, let \(\lambda\in(3,\sqrt{10})\) be the root of \(\sqrt2\lambda(\lambda^2-3)=3\lambda^2-1\). The polynomial \(g(K)=\sqrt2 K(K^2-3)-3K^2+1\) is strictly increasing on \([3,\infty)\), since \(K-1/K\ge8/3>\sqrt2\) there. Also \(g(3)=18\sqrt2-26<0\) and \(g(\sqrt{10})=7\sqrt{20}-29>0\) by squaring. Therefore \eqref{eq:middle-11} holds for every \(K\ge\lambda\) with \(K^2\le n-1\), as \(0\le r\le1\). In each excluded range every maximizer has exactly two levels by Theorem~\ref{thm:structure}. The finite maximum and all its ties follow as in Section~\ref{sec:middle-2}.

\subsection{A bound on the remaining multiplicities}\label{sec:middle-5}

Suppose a three-level maximizer in the target range remains. By Section~\ref{sec:middle-4}, \(K^2<10\). Use the orientation from Section~\ref{sec:middle-1} and set \(s=lx/k>0,\ q=(x+y)/(1+x)\in(0,1)\). The quantities in \eqref{eq:middle-5} satisfy
\[
a=q^2/k,\quad b_0=q(1-q)/(ks),\quad
 L_0\le l\rho=ks(1-q)/q .
\]
Consequently the right side of \eqref{eq:middle-5} is at most
\begin{equation}\label{eq:middle-12}
\begin{split}
 (k+L_0)(a+b_0)+a+3b_0
 &\le (q+s(1-q))(q+(1-q)/s)+a+3b_0\\
 &\le 1+\frac{s+s^{-1}-2}{4}+\frac{1}{k}+\frac{3}{4ks}.
\end{split}
\end{equation}
The last line expands the product and uses \(q(1-q)\le1/4\). A second bound on the same right side, from \(L_0\le l\), \(a\le1/k\) and \(b_0=e(x+y)/(lx(1+x)^2)\le1/(l x^2)=l/(k^2s^2)\), is
\begin{equation}\label{eq:middle-13}
1+\frac{l+1}{k}+\frac{l}{ks^2}\left(1+\frac{l+3}{k}\right).
\end{equation}

If both \(k,l\ge20\), then \(1/4<s<4\). To check this, use \(A=k(1-s)+y,\ H=k+y^2+k^2s^2/l\). When \(s\le1/4\),
\[
A/k\ge 3/4,\qquad H/k^2\le 1/20+1/400+1/(16\cdot20),
\]
so \(K^2=A^2/H\ge900/89>10\), a contradiction. When \(s\ge4\), use \(|A|/(ks)\ge3/4-1/(4k)\ge59/80\) and \(H/(ks)^2\le(1/20+1/400)/16+1/20\), giving \(K^2\ge3481/341>10\). For \(1/4<s<4\), \eqref{eq:middle-12} is at most \(1+9/16+4/k<2\), contradicting \eqref{eq:middle-5}.

If \(k\ge100\), split into three regions. For \(1/2\le s\le2\), \eqref{eq:middle-12} is at most \(1+1/8+1/k+3/(2k)<2\). For \(s\le1/2\), \(K^2<10\) and \(A/k\ge1/2\) imply \(s^2/l>1/40-1/k-1/k^2\ge149/10000\). Hence \(l/s^2<68\), \(l<17\), and \eqref{eq:middle-13} is bounded above by \(1+18/100+(68/100)(1+20/100)<2\). For \(s\ge2\), \(|A|/(ks)\ge1/2-1/(2k)\ge99/200\). Since \(H/(ks)^2\le (1/k+1/k^2)/4+1/l\), \(K^2<10\) forces \(1/l>8791/400000\). Thus \(l<46\), \(l/s^2<12\), and \eqref{eq:middle-13} is bounded above by \(1+47/100+(12/100)(1+49/100)<2\). All three cases contradict \eqref{eq:middle-5}.

The residual possibilities therefore satisfy \(k\le99\) and \(\min(k,l)\le19\). In particular, if \(n\ge119\), then \(l=n-k\ge20\) and \(k\le19\). Here \(k\) always counts the repeated outer level on the side of the singleton, including when this side is made negative by reflection.

The reflected orientation reduces further to \(k=1\) when \(n\ge119\). In fact, suppose \(k\ge2,\ l\ge75\) in the reflected orientation. Then \(A<0\) gives \(s>1\). If \(s\ge19/4\), the inequality \(|A|/(ks)\ge1-(1+1/k)/s\ge13/19\), together with \(H/(ks)^2\le12/361+1/75\), would give \(K^2\ge12675/1261>10\). Hence \(1<s<19/4\). Keeping the \(q\)-dependence in the first line of \eqref{eq:middle-12}, the right side of \eqref{eq:middle-5} is at most
\[
1+q(1-q)\left(s-2+\frac{1+3/k}{s}\right)+\frac{q^2}{k}.
\]
The coefficient of \(q(1-q)\) is at most \(s-2+5/(2s)\), whose maximum on \([1,19/4]\) is \(249/76<10/3\) by convexity and the endpoint values. The expression after the leading \(1\) is therefore at most \((10/3)q-(17/6)q^2\le50/51<1\), contradicting \eqref{eq:middle-5}. For \(n\ge119\) the bound \(k\le19\) gives \(l\ge100\), so this excludes every reflected pair with \(k\ge2\).

For \(n\ge119\) and \(K\le\sqrt2\) the original orientation is mandatory by Section~\ref{sec:levels-2}. In this range one can also exclude \(k\ge5\). Indeed \(l\ge100\) and \(A>0\) give \(s<1+1/k\le6/5\). If \(s\le3/10\), then \(A/k\ge7/10\) and \(H/k^2\le1/5+1/25+9/10000\), giving \(K^2\ge4900/2409>2\). On \([3/10,6/5]\) the coefficient \(s-2+(1+3/k)/s\) in the preceding display is at most \(109/30\) by convexity of \(s-2+8/(5s)\) and its endpoint values. The displayed expression is at most \(1+(109/30)q-(103/30)q^2\le1+11881/12360<2\). Therefore the only remaining \(k\) in this range are \(2,3,4\), using Section~\ref{sec:middle-1}.

\section{Uniform exclusion in dimensions at least seventeen}\label{sec:uniform}
Assume \(n\ge17\) and \(119/100<K\le\sqrt{n-2}\). Suppose there is a three-level global maximum. Orient its shifted vector as in Section~\ref{sec:middle-1}, so its entries are \(k\) copies of \(-p\), one copy of \(-py\), and \(l\) copies of \(px\), with \(k+l=n\), \(p,x>0\), and \(0<y<1\). The original orientation has \(k\ge2,\ l\ge2\) and \(K<2\). The reflected orientation has \(k\ge1,\ l\ge3\) and \(K>\sqrt2\). These follow from Section~\ref{sec:middle-1} and the singleton sign in Section~\ref{sec:levels-2}. Section~\ref{sec:middle-4} already excludes \(K\ge\lambda\) for \(\lambda<\sqrt{10}\), so assume \(K^2<10\).

\subsection{Compact ranges independent of the larger multiplicity}\label{sec:uniform-1}

Put \(u=lx,\ h=1/l,\ x=uh,\ A=k+y-u,\ H=k+y^2+ux\). Thus \(p=H^{-1/2}\), \(K^2=A^2/H\), and \(A\) is positive in the original orientation and negative in the reflected orientation.

We first exclude \(k\ge20\). In the original orientation put \(s=u/k\), so \(s<1+1/k\). If \(s\le1/4\), then \(A/k\ge3/4\) and \(H/k^2\le1/20+1/400+1/32\), giving \(K^2>4\). For \(1/4<s<4\), the right side of \eqref{eq:middle-5} is at most \(1+9/16+4/k<2\) by \eqref{eq:middle-12}. Here and below, \(s+1/s-2\le9/4\) on \([1/4,4]\) by convexity. In the reflected orientation \(s>1\) and \(l\le19\) by Section~\ref{sec:middle-5}. For \(1<s\le4\) use the same bound. For \(s\ge4\), use the notation \(L_0,a,b_0,\rho\) of Section~\ref{sec:middle-3}. Then \(L_0\le15\), \(a\le1/k\), and \(b_0\le l/u^2\) by Section~\ref{sec:middle-5}. The right side of \eqref{eq:middle-5} is at most
\[
1+\frac{16}{k}+\left(1+\frac{18}{k}\right)\frac{l}{ks^2}
 \le 1+\frac{16}{20}+\left(1+\frac{18}{20}\right)\frac{19}{320}<2 .
\]
Each case contradicts \eqref{eq:middle-5}.

In the original orientation \(u<k+1\). To bound \(u\) from below, let \(G_i\) denote a sum of \(i\) independent rate-one exponentials, and use independent copies for distinct sums and for the singleton. The density of \(G_i\) at \(v>0\) is \(v^{i-1}e^{-v}/(i-1)!\), by convolution with the exponential density and induction on \(i\). The density of \(G_k+yE\) at \(v\ge0\) is at most \(v^{k-1}/(k-1)!\), since the density of \(G_k\) satisfies this bound at every point of \([0,v]\). Conditioning on \(xG_l\), and integrating its gamma density, gives
\[
F\le \sqrt H\,\frac{u^{k-1}}{(k-1)!}
              \prod_{j=1}^{k-2}(1+j/l)\le \sqrt H\,u^{k-1}.
\]
An empty product is one. The second inequality uses \(1+j/l\le1+j\). If \(u\le1/32\) and \(k=2\), then \(\sqrt H<7/4\), so \(F<7/128\), and \(K<\sqrt3\) by Cauchy-Schwarz on the three negative entries. If \(u\le1/32\) and \(k\ge3\), then \(\sqrt H<k+2\) and \(F<(k+2)/32^{k-1}\le5/1024<1/64\).

A feasible witness has eight negatives \(-p_*\), ten positives \(p_*X\), and \(N-18\) zeros. Here \(p_*=(8+10X^2)^{-1/2}\) and \(K=(8-10X)/\sqrt{8+10X^2}\). The latter function strictly decreases on \([1/5,1/2]\), takes a value above \(2\) at \(1/5\) and a value below \(119/100\) at \(1/2\). Its value at \(7/25\) exceeds \(\sqrt3\) by squaring. Direct integration of the two gamma densities gives
\[
F_*=\binom{16}{9}\sqrt{8+10X^2}\,\frac{X^7}{(1+X)^{17}}.
\]
The function \(X^7/(1+X)^{17}\) grows on \([1/5,1/2]\) since the derivative has the sign of \(7-10X\). Using \(\sqrt8>14/5\) in this formula at \(X=1/5\) gives \(F_*>1/64\) throughout. Using \(X=7/25\) gives \(F_*>7/128\) when \(K\le\sqrt3\). The respective rational comparisons are \(11440(14/5)(1/5)^7/(6/5)^{17}>1/64\) and \(11440(14/5)(7/25)^7/(32/25)^{17}>7/128\). Thus \(u>1/32\) at the original maximum.

In the reflected orientation \(u>k+y>k\). To bound it above, put
\begin{equation}\label{eq:uniform-1}
Z=A(3H-A^2)-2(k+y^3-ux^2),\qquad J=3(A^2-H).
\end{equation}
By \eqref{eq:middle-7}, \(J>0\) and the stationary mean is \(z_0=Z/J\in(y,1)\). If \(u\ge20(k+1)\), put \(\alpha=1-(k+y)/u\in[19/20,1]\). Then
\[
Z/u^3=\alpha^3-3\alpha h+2h^2-3\alpha(k+y^2)/u^2-2(k+y^3)/u^3 .
\]
The first three terms are increasing in \(\alpha\) and decreasing in \(h\) on \([19/20,1]\times[0,1/3]\) because the partial derivatives are \(3\alpha^2-3h>0\) and \(-3\alpha+4h<0\). The full expression is at least
\[
(19/20)^3-19/20+2/9-3/800-1/16000>1/8 ,
\]
using \(k+1\ge2\). Since \(J\le3u^2\), we get \(z_0>u/24>1\), a contradiction.

The closed rectangles used below are therefore the following. They contain the physical points and permit the continuous parameter \(h=0\) in the test.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lllll>{\raggedright\arraybackslash}X@{}}
\toprule
Orientation & \(k\) & \(u\) & \(y\) & \(h\) & Offset constraints \\
\midrule
Original & \(2,\ldots,19\) & \([1/32,k+1]\) & \([0,1]\) & \([0,1/\max(2,17-k)]\) & \(A\ge0,\ (119/100)^2H\le A^2\le4H\) \\
Reflected & \(1,\ldots,19\) & \([k,20(k+1)]\) & \([0,1]\) & \([0,1/\max(3,17-k)]\) & \(A\le0,\ 2H\le A^2\le10H\) \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Two comparisons for a weighted mean}\label{sec:uniform-2}

Set \(e=1-y,\ q=(x+y)/(1+x),\ a=q^2/k,\ b=e q/[u(1+x)],\ R=u/(x+y)\), and \(\rho=ex/(x+y)\). For \(d=3,4\) let \(W_d\) have density proportional to
\[
w(1-w)^k(1-\rho w)^l(1-ew)^{-d},\qquad 0\le w\le1 .
\]
These variables are used only at physical points, where \(0<\rho<e<1\). The substitution of Section~\ref{sec:middle-3} gives \(z_0=y\,\mathbb E[(1-eW_3)^{-1}]\). There the necessary second-variation inequality is
\begin{equation}\label{eq:uniform-2}
a+b-(1+a+\rho b)\mathbb E W_4\ge0 .
\end{equation}

Let \(L_d=e\max(R-d,0)\). Since \(l\rho=eR\), the log derivative of the density of \(W_d\) divided by a density proportional to \(w(1-w)^{k+L_d}\) is
\[
\frac{L_d}{1-w}-\frac{l\rho}{1-\rho w}+\frac{de}{1-ew}
 \ \ge\ \frac{L_d}{1-w}+\frac{e(d-R)}{1-\rho w}\ \ge0 .
\]
The last inequality uses \(1/(1-w)\ge 1/(1-\rho w)\) when \(R\ge d\), and \(L_d=0\) otherwise. An increasing density ratio implies a larger mean by the covariance identity in Section~\ref{sec:middle-3}. The beta mean, evaluated by integration by parts, is \(2/(k+3+L_d)\).

If \(R<d\), a second comparison is available. The density ratio to \(w(1-w)^k(1-ew)^{-(d-R)}\) increases, since its log derivative is \(eR/(1-ew)-l\rho/(1-\rho w)\ge0\). The ratio of \((1-ew)^{-(d-R)}\) to the first seven terms of its power series in \(w\) is increasing as well. Indeed every omitted term has degree at least seven, so each monomial in the tail divided by the positive polynomial of degree at most six is increasing on \((0,1)\). Set \(g=e(d-R)>0\) and
\begin{equation}\label{eq:uniform-3}
T_0=1,\quad
 T_j=T_{j-1}\bigl(g+(j-1)e\bigr)\frac{j+1}{j(k+2+j)}
 \quad(1\le j\le6),\qquad
 B(k,g,e)=\frac{\sum_{j=0}^6 T_j(j+2)/(k+3+j)}{\sum_{j=0}^6 T_j}.
\end{equation}
The recurrence incorporates the series coefficients and the ratios of the integrals of \(w^{j+1}(1-w)^k\), obtained by integration by parts. Thus \(B(k,g,e)\le\mathbb E W_d\). It increases weakly in \(g,e\): increasing either raises the ratios \(T_j/T_{j-1}\), making the likelihood ratio on \(j\) increasing, and \((j+2)/(k+3+j)\) increases with \(j\). The covariance identity then applies on this finite set.

\subsection{Complete sign tests and arithmetic}\label{sec:uniform-3}

On each rectangle use the following tests. A box closes if one of the required weak inequalities fails everywhere. In \eqref{eq:uniform-1} evaluate the numerator as
\[
Z=-k(k-1)(k-2)+3k(1-k)\eta
       +\left[3A(y^2+ux)-\left((3k+\eta)\eta^2+2(y^3-ux^2)\right)\right],
 \qquad \eta=y-u ,
\]
which is the expansion of \eqref{eq:uniform-1}. Evaluate \(J=3(A^2-H)\) as written, without dividing by \(J\).

\noindent\textbf{1.} Test both offset inequalities and the sign of \(A\) from the table. Test \(yJ\le Z\le (y+2e/(k+3))J\). The latter uses the stochastic upper bound for \(z_0\) in Section~\ref{sec:middle-4}, whose comparison is valid in both orientations.

\noindent\textbf{2.} If the interval lower bound for \(x+y\) is zero, use only the further test
\[
0\le ((k+1)a-2)+\left[\frac{ue}{k(1+x)^2}(x+y)+
                     \left((k+3)b+\left(\frac{e}{1+x}\right)^2\right)\right].
\]
   This follows from \eqref{eq:uniform-2} using \(\mathbb E W_4\ge2/(k+3+L_4)\): expand to \(2\le(k+L_4+1)a+(k+L_4+3-2\rho)b\), bound \(L_4\le l\rho\), and cancel \(x+y\) in the terms \(l\rho\,a\) and \(l\rho\,b\). Then stop evaluating this box and subdivide it if it has failed to close.

\noindent\textbf{3.} Otherwise put \(M=\max(R-4,0)\) and
\[
B_0=\left[Ma+\bigl(k+3+e(M-2x/(x+y))\bigr)\frac{q}{u(1+x)}\right]
                -\frac{((k+1)/k)(q+1)}{1+x}.
\]
   Require \(0\le(1-k)/k+e B_0\) if \(k>1\), or \(0\le B_0\) if \(k=1\). This factors the inequality \(2\le(k+L_4+1)a+(k+L_4+3-2\rho)b\) using the exact \(L_4=eM\). It uses \(q-1=-e/(1+x)\), and for \(k=1\) divides by \(e>0\).

\noindent\textbf{4.} For each \(d=4,3\), form a point lower bound \(m_d\) for \(\mathbb EW_d\), by taking the lower endpoint of the interval \(2/(k+3+\max\{e(R-d),0\})\). If the upper endpoint of \(e(R-d)\) is negative, also compute \eqref{eq:uniform-3} at \(g\) equal to the negative of that upper endpoint and \(e\) equal to the lower endpoint of the interval for \(e\). Raise \(m_d\) to the larger of the two lower endpoints. Accumulate the numerator and denominator of \eqref{eq:uniform-3} in increasing order of \(j\), starting from \(2/(k+3)\) and \(1\). Test
\[
0\le (a+b)-(1+a+\rho b)m_4,\qquad
    0\le Z(1-e m_3)-yJ .
\]
   The first follows from \eqref{eq:uniform-2}. For the second, the function \(w\mapsto(1-ew)^{-1}\) has nonnegative second derivative on \([0,1]\), so it lies above its tangent line at \(m_3\). The slope there is nonnegative and \(\mathbb EW_3\ge m_3\). Integrating the tangent line gives \(z_0\ge y/(1-e m_3)\), with \(1-e m_3>0\) since \(m_3<1\).

\noindent\textbf{5.} Finally require
\[
0\le \bigl(y(1+a+xC)\bigr)J-Z\bigl(1+y(a-C)\bigr),
    \qquad C=\frac{e^2}{u(1+x)^2}.
\]
   This is \eqref{eq:middle-4} multiplied by \(yJ>0\), with the stationary value \(Z/J\) substituted for \(z_0\).

Use intervals with integer endpoints in units of \(2^{-48}\). Round each rational constant outward. Addition and subtraction use exact endpoint sums and differences. For multiplication and positive-denominator division take the smallest and largest values at all four endpoint pairs, rounding down and up, respectively. For squaring set the minimum to zero when the interval crosses zero. A maximum with zero acts on each endpoint. In \eqref{eq:uniform-3} multiply \(T_{j-1}\) first by \(g+(j-1)e\), then by the rational \((j+1)/(j(k+2+j))\). Use \(A=(k+y)-u\), \(x=uh\), \(ux=u\cdot x\), \(y^3=y(y^2)\), \(ux^2=u(x^2)\), \(a=q^2(1/k)\), \(b=e(q/[u(1+x)])\), and \(\rho=e(x/(x+y))\). Use outward-rounded rational factors \(1/k\), \(2/(k+3)\), and \((j+2)/(k+3+j)\) in the displayed products. Multiply the lower and upper offset bounds by \(H\) before subtracting from \(A^2\).

For each rectangle start at depth zero with endpoints rounded outward, then apply tests 1-5 in order, closing a box when an upper bound for a required nonnegative quantity is strictly negative or a lower bound for a required nonpositive quantity is strictly positive. Otherwise bisect at the floored dyadic midpoint of the coordinate with largest weighted interval width, with weights \(1,1,4\) for \(u,y,h\) and ties in that order. Use closed children sharing the midpoint and process the upper child first. All 37 rectangles close with the depth limit 60 and visit limit 600,000. The largest observed depth is 32, and the largest visit count for a rectangle is 45,945. This excludes every three-level global maximizer, including any candidate tied with a two-level maximizer. The companion code includes \texttt{check\_uniform.py}.

\section{Comparison of sign classes in dimension four}\label{sec:four}
The comparisons in Sections~\ref{sec:four-2}--\ref{sec:four-4} give the inner part of the dimension-four profile. By Theorem~\ref{thm:structure}, every maximizing shifted normal has full support throughout \(1<K<2\).

\subsection{A single positive coordinate}\label{sec:four-1}

The argument in this section holds for every \(n\ge4\) and \(K\ge1\) on the sign stratum with one strictly positive coefficient and all \(n\) others strictly negative. Put \(m=n-1\). Write the shifted coefficients as \(p,-d_1,\ldots,-d_n\), with all \(p,d_i>0\). Fix \(p\) and vary the \(d_i\) at fixed sum \(p+K\) and fixed squared sum \(1-p^2\). At a local maximum of the density, the expression \(\sum_i \log(p+d_i)\) has a constrained local minimum because \(F=p^{n-1}/\prod_i(p+d_i)\). If the magnitudes are nonconstant, Lagrange multipliers give \(1/(p+d_i)=\lambda+\mu d_i\). This equation has at most two positive roots since multiplication by \(p+d_i\) produces a nonzero polynomial of degree at most two. If the two levels are \(v<r\), then \(\mu=-1/[(p+v)(p+r)]\). A tangent vector splitting two equal small magnitudes would give second derivative of the constrained objective \(2[-1/(p+v)^2-\mu]<0\). The tangent vector is realized by a circle on the sphere of fixed squared sum in the fixed-sum affine space, and the circle stays in the positive orthant for sufficiently small time. Hence the only nonconstant pattern is \(v\) once and \(r\) repeated \(m\) times, with \(0<v<r\).

Set \(x=p/r,\ y=v/r\) for this pattern. Then \(0<y<1\) and
\[
K=\frac{m+y-x}{\sqrt{m+y^2+x^2}},\qquad
 KF=\frac{(m+y-x)x^m}{(1+x)^m(x+y)}.
\]
The derivative of the first expression with respect to \(x\) is negative when its numerator is positive, so this defines \(x\) locally as a differentiable function of \(y\) at fixed \(K\). Write \(D=mx+m+xy+y^2\), \(N=m-my+x^2+xy\), so \(x'=N/D\). Differentiating the logarithm of the second expression gives
\[
\frac{d}{dy}\log(KF)
 =\frac{m(y-1)B}{x(x+1)(x+y)D},
 \qquad B=3x^2-(m-2)x+(x-m)y.
\]
At a stationary point, \(B=0\). If \(x\ge m\), all terms in \(B=x(3x-m+2)+(x-m)y\) are nonnegative and its first term is positive. Hence \(x<m\). At \(B=0\), substitute \(y=x(3x-m+2)/(m-x)\) into \(DB_y+NB_x\) to obtain
\[
\frac{2(x+1)}{x-m}
 \left[(7m+2)x^2-(5m^2-2m)x+m^3-m^2\right]<0.
\]
The bracket is positive because its leading coefficient is positive and its discriminant is \(-3m^2(m^2-4)<0\) for \(m\ge3\). Hence the second derivative of \(\log(KF)\) is strictly positive there. This excludes \(0<y<1\). A local maximizer on the sign stratum must have all negative shifted coordinates equal. In the original \(a\)-coordinates its positive-side entry is \(\sqrt{n/(n+1)}\) and the other entries are \(-1/\sqrt{n(n+1)}\), by the unit norm and zero sum. In dimension four this is \(a^{(1)}\).

\subsection{Two equal positive coordinates}\label{sec:four-2}

The argument in this section holds for \(K\ge1\) whenever all five shifted coordinates are nonzero and precisely two are positive. The negative magnitudes at a maximum are either all equal or have pattern \((r,r,v)\) with \(0<v<r\), by the product variation in Section~\ref{sec:foundation-7-3}. Its \(K<\sqrt2\) hypothesis is used only to obtain strict signs when zeros are initially allowed. If the two positive shifted coordinates are equal to \(p\), take \(x=p/r,\ y=v/r\). Then
\[
L_2=2+y-2x,\quad H_2=2+y^2+2x^2,\quad K=L_2/\sqrt{H_2},
 \qquad KF=L_2\,\frac{x^2}{(x+1)^2(x+y)}
                         \left(\frac{2}{x+1}+\frac{y}{x+y}\right).
\]
The formula for \(F\) follows by differentiating \(z^3/[(z+r)^2(z+v)]\) at \(z=p\), using the equal-coordinate limit of the divided difference in Section~\ref{sec:foundation-6}. At fixed \(K\), write \(D_2=xy+2x+y^2+2\) and \(N_2=x^2+xy-y+1\), so \(x'=N_2/D_2\). The derivative of \(KF\) is
\[
\frac{6x(y-1)(2x-y-2)}{(x+1)^4(x+y)^3D_2}\,P,\qquad
 P=(1-x)y^2-4x^2y-x^3(1-x).
\]
On \(0<y<1,\ K\ge1\), one has \(0<x\le3-\sqrt6<3/5\). Indeed \(K\) increases with \(y\) at fixed \(x>0\) on \(0\le y\le1\), since \(H_2-L_2y=2(1-y+x^2+xy)>0\). Replacing \(y\) by \(1\) and using \(L_2>0\) and \(K\ge1\) gives \(x\le3-\sqrt6\). On this range the derivative multiplier of \(P\) is positive. Each fixed \(0<x<3/5\) has a unique positive root \(y_0(x)\) of \(P=0\), by its quadratic formula. The polynomial \(H_P=D_2P_y+N_2P_x\) is positive at that root. To verify this, the resultant in \(y\), with the order \(P,H_P\), equals
\[
x^3(x-1)(x+1)^4
 [x^6-11x^5+9x^4-2x^3+176x^2-105x+16].
\]
This identity can be checked by the determinant of the Sylvester matrix from the two displayed polynomial definitions. The bracket is positive on \(0<x<3/5\), because \(x^4(9-11x)>0\) and \(176x^2-2x^3\ge(874/5)x^2\), with \(4(874/5)16>105^2\). Thus \(H_P\) is nonzero at \(y_0(x)\). The positive root is continuous on this interval, and the quadratic formula gives \(y_0(x)/x^{3/2}\to1\) as \(x\downarrow0\). Substitution into \(H_P\) gives \(H_P/y_0(x)\to4\). Therefore \(H_P>0\) at every positive root in the required range. At a stationary point the derivative of \(P\) along the fixed-\(K\) curve is \(H_P/D_2>0\), giving a strict local minimum. Thus if the positive pair is equal at a maximizer, the negative triple is also equal. This gives \(a^{(2)}\).

\subsection{Two unequal positive coordinates}\label{sec:four-3}

Here \(7/6\le K\le\sqrt2\), which contains \([K_1,\sqrt2]\) since \(K_1^2=113569/81323>49/36\). By Section~\ref{sec:foundation-7-3} the negative magnitudes have the form \((r,r,yr)\), with \(r>0\) and \(0<y\le1\). Let the positive coefficients be \(p>q>0\), and put \(x=(p+q)/r\), \(w=pq/r^2\). Then \(0<w<x^2/4\). Define
\[
\begin{split}
 L&=2+y-x,\qquad H=2+y^2+x^2-2w,\qquad K=L/\sqrt H,\\
 U&=(y+2)w^2+(2xy+x-y)w+x^2 y,\qquad
 V=(w+x+1)^2(w+xy+y^2),\qquad G=L U/V .
 \end{split}
\]
Here \(G=KF\). Indeed, put \(P=p/r\), \(Q=q/r\), and use the divided difference of \(z^3/[(z+1)^2(z+y)]\) at \(P,Q\), then multiply by \(K/r=L\). Bringing to a common denominator and using \(P+Q=x,\ PQ=w\) gives \(U/V\). For fixed \(K\), one has \(w=(2+y^2+x^2-L^2/K^2)/2\). Its partial derivatives with respect to \(x,y\) are \((Lx+H)/L,\ (Ly-H)/L\). All \((x,y)\) in a sufficiently small neighborhood when \(0<y<1\) are feasible, since the strict inequalities on \(w\) persist and the positive roots of \(X^2-xX+w\) recover distinct \(P,Q\).

To bound the domain of the polynomial certificate, first use \(K^2\le2\), which implies \(4y-y^2-2(2+y)x-x^2+4w\le0\). At \(x=9y/20\) the expression with \(w=0\) is \(y(11/5-(841/400)y)>0\), and it strictly decreases in \(x>0\). Hence \(x>9y/20\). Next \(w\le x^2/4\) gives \(K\le(2+y-x)/\sqrt{2+y^2+x^2/2}\), a decreasing function of \(x\) for \(0<x<2+y\). At \(x=(1+y)/2\) its square is \(2(3+y)^2/(17+2y+9y^2)\), strictly below \(49/36\) because \(185-334y+369y^2>0\) by its negative discriminant. Hence \(x<(1+y)/2\).

Use \(T_x=Lx+H,\ T_y=Ly-H\). For \(i=x,y\), define the following polynomial by exact division:
\[
E_i=\frac{\big[L\partial_i(LU)+T_i\partial_w(LU)\big]V
       -(LU)\big[L\partial_i V+T_i\partial_w V\big]}{(w+x+1)L}.
\]
Thus the fixed-\(K\) derivatives of \(G\) are \(V^{-2}(w+x+1)E_i\). The following exact arithmetic certificate proves positivity of a combination of those derivatives. Form and expand the polynomial
\[
C(Z,Y,J)=
 \left.\frac{\big[x(y^2+2)+4(1-y)\big]E_x+2(y^2+2)E_y}{x}
 \right|_{\displaystyle w=x^2J/4,\quad x=(9Y+Z(10+Y))/20,\quad y=Y},
\]
where the substitution for \(w\) precedes the substitutions for \(x,y\). In the last expression the quotient is polynomial after substituting \(w=x^2J/4\). The certificate is that \(C\) has coordinate degrees \((8,11,4)\) and its 540 tensor-product Bernstein coefficients on \([0,1]^3\) consist of 483 strictly positive coefficients and 57 zeros. Also \(C(1,1,1)>0\). For independent reimplementation, use exact rational arithmetic, expand the displayed polynomial from \(L,H,U,V,T_i\) and let \(c_{\nu}\) be the resulting power coefficient of \(Z^{\nu_1}Y^{\nu_2}J^{\nu_3}\). For each index \(0\le i_j\le d_j\) with \(d=(8,11,4)\), compute
\[
b_i=\sum_{0\le\nu_j\le i_j}\! c_\nu
               \prod_{j=1}^3\frac{\binom{i_j}{\nu_j}}{\binom{d_j}{\nu_j}}.
\]
Check the two coefficient counts and the strict positivity at the corner, which is \(b_{(8,11,4)}\). The coefficient formula follows by expanding each monomial in the Bernstein basis using \(s^\nu\sum_{k=0}^{d-\nu}\binom{d-\nu}{k}s^k(1-s)^{d-\nu-k}\) and taking the product in the three coordinates. Thus the checked coefficient conditions imply \(C>0\) for \(0<Z,J<1,\ 0<Y\le1\), since the basis function at index \((8,11,4)\) is \(Z^8Y^{11}J^4>0\) there. The bounds above put feasible \(x,w,y\) in this range under \(Z=(20x-9y)/(10+y)\), \(J=4w/x^2\).

In particular the fixed-\(K\) derivative
\[
G_y+\left(\frac{2(1-y)}{y^2+2}+\frac{x}{2}\right)G_x
\]
is positive. This excludes a local maximum with \(0<y<1\). At \(y=1\), symmetry gives \(G_y+(x/3)G_x=0\). To verify this identity, consider the direction \(dy=1,\ dx=x/3\) at fixed \(K\). The physical scale \(r=K/L\) has derivative \(-r/3\) because \(dL=L/3\), so the negative magnitudes have derivatives \((-r/3,-r/3,2r/3)\). The positive sum \(rx\) has derivative zero. The fixed norm also gives zero derivative of the positive squared sum since the negative magnitudes are equal before varying them. The two positive coordinates are distinct, so they each have derivative zero. At equality the three negative magnitudes have equal partial derivatives of the smooth symmetric function \(F\), and their derivatives sum to zero. This proves the identity for \(G=KF\). The strictly positive combination at \(y=1\) is then \((x/6)G_x\), so increasing \(x\) with \(y=1\) improves the value. Thus no maximizer in this range has two unequal positive shifted coordinates.

\subsection{Comparison of the normals with two coordinate values}\label{sec:four-4}

Write \(a=\sqrt{3/10}\), \(b=\sqrt{2/15}=2a/3\), and \(c=2/\sqrt5\) for the constants in this section. Let \(B_j=6A_4(a^{(j)},t)/\sqrt5\). The formulas for these three normals in \eqref{eq:branches} follow by integrating the product of the two gamma densities for the positive and negative exponential sums in the unnormalized shifted coordinates. Specifically, a sum of \(j\) exponential variables with common scale \(h\) has density \(s^{j-1}e^{-s/h}/((j-1)!h^j)\) for \(s>0\), by convolution induction. The product integral is evaluated using \(\int_0^\infty s^3e^{-\lambda s}\,ds=6/\lambda^4\). The factor \(\sqrt5/6\) follows from Section~\ref{sec:foundation-1}, \eqref{eq:foundation-2}, and homogeneity of \(F\).

For \(0<t<b\), subtraction gives
\[
B_3-B_2=\frac{6t(1/10-t^2)}{(a+b)^4}.
\]
Put \(u=t/a\) and \(\gamma=c/a=2\sqrt6/3\). For \(0\le u<1\),
\[
\frac{B_2}{B_1}=\frac{27}{4}\frac{(1-u)^2(u+2/3)}{(\gamma-u)^3}.
\]
Its logarithmic derivative has the sign of \(2-\gamma/3+(4/3-3\gamma)u\), which is negative for \(u\ge 1/2\) since \(\gamma>16/11\). At \(u=2/3\) the ratio is \(1/(\gamma-2/3)^3>1\), using \(\sqrt6<5/2\). It tends to zero as \(u\uparrow1\). Hence \(B_2>B_1\) on \([a/2,b]\), and \(B_1=B_2\) has a unique solution \(t_{\rm out}\) in \((b,a)\). In particular \(a^{(1)}\) never maximizes in the new comparison range \(K\ge K_1=(2-3(21/200))/\sqrt{2+3(21/200)^2}\), \(t\le b\), because \(K_1^2=113569/81323>15/11=K(a/2)^2\). Also \(K_1^2<5/3\) by cross multiplication, so the switch at \(t=1/\sqrt{10}\) occurs above this range's lower endpoint.

\section{The outer range in dimension four}\label{sec:outer}
Use \(A_4,a^{(j)},B_j\) from Sections~\ref{sec:intro} and~\ref{sec:four-4}. Fix \(n=4\) and \(\sqrt{2/15}\le t<2/\sqrt5\), equivalently \(\sqrt2\le K<2\). Put \(b_*=\sqrt{2/15}\), \(a_*=\sqrt{3/10}\), \(c_*=\sqrt{4/5}\), and \(t_0=101/250\). The assertion is that the maximizing normals here are exactly the permutations of the normals attaining \(\max(B_1(t),B_2(t))\), with \(B_2=0\) for \(t\ge a_*\) and \(M_4=\sqrt5\max(B_1,B_2)/6\).

\subsection{Sign classes}\label{sec:outer-1}

By Theorem~\ref{thm:structure}, a positive-volume maximum has full shifted support and at most three distinct levels. It has at least three negative entries because their magnitudes sum to \(K\) plus the strictly positive sum of the positive entries, and two magnitudes sum to at most \(\sqrt2\) by Cauchy-Schwarz. In the one-positive class Section~\ref{sec:four-1} leaves only \(a^{(1)}\). With two equal positive entries, Section~\ref{sec:four-2} leaves only \(a^{(2)}\). That argument assumes \(K\ge1\) and strict signs, which hold here. With two unequal positives, the at-most-three-level result forces all three negatives to agree. After sorting the positive pair, the original normal then has the form \((a_1,a_2,-s/3,-s/3,-s/3)\), where \(a_1>a_2>t\) and \(s=a_1+a_2\).

\subsection{Strict comparison on the feasible domain}\label{sec:outer-2}

The norm equation is \(a_1^2+a_2^2+s^2/3=1\). Solving for \(a_1>0\) at \(u=a_2\) gives \(\psi(u)=(\sqrt{12-15u^2}-u)/4\). From \((a_1-a_2)^2=2-5s^2/3\) we get \(s<2a_*\), hence \(u<a_*\). For \(0\le u\le a_*\), \(u+\psi(u)\) is increasing, because its derivative is \((3-15u/\sqrt{12-15u^2})/4\), which is positive below \(a_*\). Thus the feasible domain has
\[
b_*\le t<a_*,\qquad t+\psi(t)\le s<2a_*.
\]
For fixed \(t\), set \(T=t+s/3\), \(D=10s^2/9-1/2\), and
\[
P=T^3(2-5s^2/3)+3TD(2s^2/3-1/2-st+t^2).
\]
The divided difference from Section~\ref{sec:foundation-6} applied to the unnormalized shifted coefficients, and the homogeneity of \(F\), give
\[
\frac{6}{\sqrt5}A_4(a,t)
 =\frac{1}{a_1-a_2}\left[\left(\frac{a_1-t}{a_1+s/3}\right)^3-
                            \left(\frac{a_2-t}{a_2+s/3}\right)^3\right]
 =\frac{P}{D^3}.
\]
Indeed \(D=(a_1+s/3)(a_2+s/3)\), and for \(U_i=(a_i-t)/(a_i+s/3)\) one has \((U_1-U_2)/(a_1-a_2)=T/D\). Use \(U_1^2+U_1U_2+U_2^2=(U_1-U_2)^2+3U_1U_2\) and \(a_1a_2=2s^2/3-1/2\). The rational expression also gives the equal-pair value at \(s=2a_*\) by continuity.

For \(b_*\le t\le t_0\), the derivative in \(s\) is \((DP_s-3PD_s)/D^4\). Use the following closed rectangles, with all displayed decimals exact:

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}XX@{}}
\toprule
Interval for \(t\) & Interval for \(s\) \\
\midrule
\([0.365,0.385]\) & \([1.064,1.1]\) \\
\([0.385,0.395]\) & \([1.070,1.1]\) \\
\([0.395,0.401]\) & \([1.073,1.1]\) \\
\([0.401,0.404]\) & \([1.074,1.1]\) \\
\bottomrule
\end{tabularx}
\end{center}

The first left endpoint is below \(b_*\) and \(2a_*<1.1\), by squaring. For each row with lower endpoints \(t_L,s_L\), check \(12-15t_L^2>(4s_L-3t_L)^2\) with \(4s_L-3t_L>0\). This gives \(t_L+\psi(t_L)>s_L\). The monotonicity above puts the whole segment from the physical \(s\) to \(2a_*\) in the rectangle whenever \(t\) is in that row. On the rectangle \(D>0\) since \(s>1\). Substitute \(s=s_L+(1.1-s_L)u,\ t=t_L+(t_R-t_L)v\) in \(DP_s-3PD_s\). If \(c_{ij}\) is the power coefficient of \(u^iv^j\), all 28 coefficients
\[
\sum_{i=0}^r\sum_{j=0}^q c_{ij}
 \frac{\binom ri}{\binom6i}\frac{\binom qj}{\binom3j},
 \qquad 0\le r\le6,\quad 0\le q\le3
\]
are strictly positive in each row. The coordinate degrees are \((6,3)\). This exact rational test uses the same binomial expansion as Section~\ref{sec:four-3}. Since the Bernstein basis is nonnegative and sums to one, the derivative is strictly positive. Every unequal pair therefore loses to \(a^{(2)}\) on this interval.

For \(t_0<t<a_2\), compare a fixed \(a\) of this form at offsets \(\tau\in[t_0,t]\). With \(\alpha=s/3\), the fundamental theorem of calculus gives the normalized volume as
\[
\frac{3(\tau+\alpha)}{a_1-a_2}
 \int_{a_2}^{a_1}\frac{(x-\tau)^2}{(x+\alpha)^4}\,dx.
\]
Divide by \(B_1(\tau)=(16/25)(c_*-\tau)^3\). The logarithmic derivative in \(\tau\) of the positive, \(\tau\)-dependent part of the integrand is
\[
-\frac{2c_*+\tau-3x}{(x-\tau)(c_*-\tau)}+\frac1{\tau+\alpha}.
\]
K\"onig \cite[Section~4(vii)]{konig} gives the integral comparison idea. The factor \(3\) comes from differentiating the cube. It is independent of \(\tau\) and cancels in the logarithmic derivative. The strict comparison follows from the feasible-domain bounds above and the sign estimate below. Since \(\psi'(u)=(-1-15u/\sqrt{12-15u^2})/4<0\) on \([t_0,a_*]\), one has \(x\le a_1=\psi(a_2)\le\psi(t_0)<0.6717\). Also \(\alpha>1.074/3=0.358\) by the last rectangle's lower bound at \(0.401\) and the increasing function \(u+\psi(u)\). The rational inequalities \(0.8944<c_*<0.8945\) and \(\psi(t_0)<0.6717\) follow by squaring. Hence the logarithmic derivative is bounded above by
\[
-\frac{0.1777}{0.2677\cdot0.4905}+\frac{1}{0.762}<0 .
\]
The ratio strictly decreases. At \(t_0\) it is strictly below one since the first comparison bounds the numerator by \(B_2(t_0)\), and \(B_2(t_0)<B_1(t_0)\). For the latter comparison use \(t_0<a_*<0.5478\), the formulas \(B_2(t_0)=(108/25)(a_*-t_0)^2(t_0+2a_*/3)\), \(B_1(t_0)=(16/25)(c_*-t_0)^3\), and
\[
108(0.5478-t_0)^2(t_0+2\cdot0.5478/3)
 <16(0.8944-t_0)^3 .
\]
The decimal bounds and final inequalities are rational checks. This excludes the unequal pair at every remaining offset where it has two strictly positive shifted entries. With the branch ratio in Section~\ref{sec:four-4}, this establishes the outer comparison and all equality cases, including at the unique crossing \(t_{\rm out}<t_0\).

\subsection{Separate curvature certificate}\label{sec:outer-3}

The same unequal-pair class can be excluded at a maximum by reflecting the shifted vector. It is then \((-p,-py,px,px,px)\) with \(p>0,\ x>0,\ 0<y<1\). Use \(H,A,D,V,\mathcal D,B,T,U,P,W\) from Section~\ref{sec:middle-1}, specialized to \((k,l)=(1,3)\). Those identities derive from the finite sum in \eqref{eq:levels-6} and apply at these multiplicities. Here \(K'=-K=A/\sqrt H\). At an interior maximum \(P=0\), and \(W<0\) would give positive second derivative by \eqref{eq:middle-2}--\eqref{eq:middle-3}.

Use the two rectangles \((u,v)\in[1/3,1]\times[0,1]\) with \((x,y)=(u,v)\) and \((u,v)\in[0,1]^2\) with \((x,y)=(1/u,v)\). They cover \(x>1/3\), which follows from \(A=1+y-3x<0\). In the reciprocal rectangle take \(A=u(1+v)-3\), \(H=u^2(1+v^2)+3\) and replace each polynomial \(R=P,W\) by \(u^{\deg_x R}R(1/u,v)\). At physical points \(u>0\), so neither the zero condition nor the sign changes. Retain exactly the offset tests \(A\le0,\ A^2\ge2H\) as closed interval filters. There is no upper offset filter.

In outward-rounded arithmetic in units of \(2^{-48}\), use endpoint squares for \(A^2,H\), and nested Horner evaluation first in \(v\) then \(u\) for the integer coefficient arrays of \(P,W\). Close a box if the lower endpoint of \(A\) is positive, the upper endpoint of \(A^2\) is below the lower endpoint of \(2H\), the interval for \(P\) excludes zero, or the upper endpoint of \(W\) is negative. Otherwise bisect the wider coordinate, choosing \(u\) on ties, at the floored dyadic midpoint, using closed children with the midpoint shared and the upper child visited first. Use caps of 100 visits and depth 12 per rectangle. The direct and reciprocal cases close in 5 and 27 visits, with depths 2 and 7 respectively. Thus every feasible stationary point has positive curvature.

These comparisons, the scalar profile in Section~\ref{sec:foundation-7-2}, and the inner branch comparison in Section~\ref{sec:four-4} prove Theorem~\ref{thm:profile}(iv).

\section{Exact arithmetic and reproducibility}\label{sec:methods}

The interval calculations enclose every real operation by outward rounding. Every subdivision covers its parent by two closed children. Curvature tests close a box if it contains no feasible stationary point or if the required strict curvature sign holds throughout the box. Weighted-mean tests close a box when at least one necessary inequality fails throughout it. For example, the reflected dimension-five rectangle with \(k=2,l=3\), \(x\in[2/3,1]\) and \(y\in[0,1]\) is itself a terminal box. There \(A=2+y-3x\in[-1,1]\), while \(H=2+y^2+3x^2\ge10/3\). The upper bound on \(A^2\) is below the lower bound on \(2H\), with a strict margin also in dyadic arithmetic. The box therefore fails \(K^2\ge2\) before the stationarity or curvature polynomial is evaluated.

Supplement~1 contains the interval and polynomial programs, including an independent implementation. From the extracted directory, run \texttt{python -B independent/verify\_\textit{name}.py} with each name in Table~\ref{tab:replay}. The supplement uses Python~3 and SymPy, with Python~3.13 and SymPy~1.14.0 used for the checks reported here. The README also gives the commands for the second implementation. Each independent script ends with \texttt{ALL CHECKS PASSED}. A failed identity, an unresolved box, a nonzero exit or a missing count prevents successful replay.

\begin{table}[htbp]
\caption{Independent checks in Supplement~1.}\label{tab:replay}
\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Script name & Expected coverage \\
\midrule
\texttt{definitions} & 1,485 rational density profiles and their reflections, plus exact identities and rational bounds \\
\texttt{polynomials} & 483 positive and 57 zero inner Bernstein coefficients with a positive corner, and 112 positive outer coefficients \\
\texttt{transition} & Both tangent certificates, with 6,489 and 441 box visits \\
\texttt{curvature} & Two outer four-dimensional, six five-dimensional and 363 middle-range charts, plus the small-\(x\) inequalities \\
\texttt{uniform} & 18 original and 19 reflected rectangles, including the face \(h=0\) \\
\bottomrule
\end{tabularx}
\end{table}

The checks reported in the proof use the rational and outward-rounded interval operations specified in the corresponding sections.

\section*{Data and code availability}
The supplementary archive \texttt{supplement.zip} contains the exact rational and outward-rounded interval-arithmetic verification programs, chart definitions, and reproduction instructions for all finite-dimensional and uniform exclusions.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}